%% file: c154_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts,mathrsfs}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact support and relaxation in KMS quantum thermalization},pdfauthor={Mark Gladden},pdfsubject={C154 / D53-0077a}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\spec}{spec}

\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\diag}{diag}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Id}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}

\newcommand{\T}{T_\beta}
\newcommand{\J}{J_\rho}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\ip}[2]{\langle #1,#2\rangle_\rho}

\newcommand{\eps}{\varepsilon}
\title{Exact support and relaxation in\\KMS quantum thermalization}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Exact jump support, thermal stationarity, and relaxation speed impose distinct constraints on quantum dynamics. For an open $n$-spin Ising chain with every field and bond nonzero and finite real inverse temperature $\beta\ne0$, we characterize exact spatial return under Gibbs-root conjugation: an operator on an $r$-site interval can return into the sum of all $R$-site interval algebras only as a scalar if and only if $r+R\le n$. This yields the sharp primitive-existence threshold $2R>n$ for Kubo--Martin--Schwinger (KMS) symmetric dynamics with individually interval-supported jumps and unrestricted coherent completion. At bounded thermal bandwidth and polynomial normalized Hilbert--Schmidt noise strength, however, any fixed number of near-minimal intervals gives an exponentially small strict-KMS gap, even with nonlinear jumps and arbitrary interval placement. A positive interpolation polynomial constructs one normalized linear jump at the minimum support. For the uniform chain, keeping this jump and its completion fixed but adding a fixed nonzero multiple of the physical Hamiltonian changes the full spin spectral gap from exponentially small to $\Theta(n^{-3})$, while preserving the Gibbs state. A nonnormal resolvent estimate also controls the gap and stationary bias under a specified class of supported coefficient errors. Exact Gibbs stationarity need not survive rounding. These results distinguish the support needed for thermalization to exist from the resources needed for it to be fast.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Exact support refers to the jumps, not to the whole generator. The main claims and assumptions are summarized in Table~\ref{tab:scope}.\end{center}
\vspace{0.6em}]
\input{sections/01_introduction_model}
\input{sections/02_support_slowdown}

\input{sections/03_construction_acceleration}
\input{sections/04_robustness_discussion}
\clearpage
\onecolumn
\appendix
\numberwithin{equation}{section}
\input{sections/A_support_proof}
\input{sections/B_nonlinear_proof}
\input{sections/C_polynomial_rates}
\input{sections/D_weighted_resolvent}
\input{sections/E_perturbation}
\clearpage
\input{sections/F_leakage}
\clearpage
\small
\setlength{\bibsep}{3pt plus 1pt}
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}

%% file: sections/01_introduction_model.tex
\section{Introduction}\label{sec:intro}
How much exact spatial support is needed to thermalize an interacting quantum chain, and does the first support size that permits thermalization also permit fast relaxation? We ask these questions for engineered Markovian generators whose individual jump operators act on specified spin intervals, with no tails outside them. The coherent term completing the dissipative dynamics is allowed to be nonlocal. Thus the object of study is an exact-support constraint on the noise, not a microscopic derivation of a local system--reservoir model.

The paper has three principal conclusions. First, Gibbs-root conjugation on a nonzero open Ising chain has a sharp all-operator support threshold. An input on $r$ consecutive spins can return into the \emph{sum of all} $R$-interval algebras only as a scalar exactly when $r+R\le n$. Combined with the KMS noise-space structure~\cite{fagnola2010}, this gives primitive existence exactly when $2R>n$, provided the coherent completion is unrestricted. One boundary-supported linear jump attains this threshold.

Second, primitive existence is not a useful rate guarantee. With bounded one-particle thermal bandwidth and polynomial normalized Hilbert--Schmidt noise strength, every strictly KMS generator using a fixed number of near-minimal intervals has an exponentially small gap. The jumps may be nonlinear, there may be arbitrarily many of them on each allowed interval, and the intervals may overlap or cover the chain in union. The proof retains the original positive local noise decomposition rather than changing to a jump basis that might destroy individual supports.

Third, a single explicit architecture separates reversible and coherent relaxation. A positive interpolation polynomial gives one normalized jump at minimum support. In the uniform chain, adding $\kappa H$ with fixed $\kappa\ne0$ to its coherent completion changes the full spin gap from exponentially small to $\Theta(n^{-3})$, without changing the jump or target Gibbs state. A resolvent estimate controls a specified coefficient-error model, but rounding generally changes the stationary state. Table~\ref{tab:scope} distinguishes the assumptions of these statements.

\begin{table*}[t]
\caption{Main results and their assumptions. The bandwidth $a$ and strength $\Gamma$ are defined in Section~\ref{sec:model}. Exact support refers to individual jumps; the coherent completion may be nonlocal. A spectral gap is not a worst-start trace-distance mixing bound.}\label{tab:scope}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\toprule
Result & Target and symmetry & Resource assumptions & Conclusion\\
\midrule
Sharp support, Theorem~\ref{thm:support} & Nonzero open Ising fields/bonds; fixed $\beta\ne0$ & Input on $r$ sites; output in the entire $R$-interval sum & Scalar return iff $r+R\le n$\\
Primitive existence, Corollary~\ref{cor:threshold} & Same target; strict KMS & Interval jumps of length at most $R$; unrestricted completion & Exists iff $2R>n$\\
Nonlinear slowdown, Theorem~\ref{thm:fixedblocks} & Same target; strict KMS; bounded $\norm C$ & Fixed number of allowed intervals (not jumps), $R=\lfloor n/2\rfloor+O(1)$; polynomial $\Gamma$ & Exponentially small gap\\
Coherent family, Theorem~\ref{thm:cubic} & Uniform free Ising; strict KMS part plus $i\kappa[H,\cdot]$ & One base jump with $\tau(B^\dagger B)=1$; total $\Gamma=\eta$; fixed $\beta\ne0$, $\eta>0$, $\kappa\ne0$ & Full spin gap $\Theta(n^{-3})$\\
Coefficient stability, Theorem~\ref{thm:rounding} & Perturbed coherent family; fixed $H$ & Errors on the constructed Majorana coordinates; fixed $H$; completion recomputed & Polynomial gap and controlled stationary bias; generally not exactly Gibbs\\
\bottomrule
\end{tabularx}
\end{table*}

\paragraph{Relation to thermal samplers and locality obstructions.}
Chen, Kastoryano, and Gily\'en construct exactly detailed-balanced samplers with thermally dressed, quasi-local operators~\cite{chen2025}. Ding, Li, and Lin give finite-jump KMS constructions and the coherent-completion formula used here~\cite{ding2025}. Recent rapid-mixing and logarithmic-Sobolev results likewise use dressed or quasi-local dynamics~\cite{rouze2026,chen2026lsi}. A nonzero tail, however small, lies outside our exact-support class. The present obstruction does not rule out those samplers or their approximations.

Johnson, Ticozzi, and Viola distinguish invariance from global attraction in quasi-local, frustration-free stabilization, including finite Ising examples~\cite[Section 5.4.2]{johnson2016}. We do not impose frustration freedom on the individual local terms. Carlen, Huse, and Lebowitz prove a boundary--bulk factorization obstruction under an ergodic boundary-dissipator hypothesis~\cite{carlen2024}. Tupkary and collaborators show that local conservation laws constrain both the dissipator and the Lamb-shift Hamiltonian~\cite[Theorem 2]{tupkary2023}. Our unrestricted completion is not required to obey that boundary-local control constraint. These are distinct admissible classes, not competing versions of the same no-go theorem.

\paragraph{Relation to coherent acceleration.}
Hamiltonian acceleration is established; Li and Lu develop a quantum space-time Poincar\'e and hypocoercive framework~\cite{li2025}. Cubic boundary laws occur in boundary-dephased Ising chains~\cite{shibata2020}, harmonic networks~\cite{becker2021}, and related ground-state preparation~\cite{zhan2026}. The last work's Appendix G uses periodization and first-order analysis. Our contribution is the exact finite-temperature, open-chain, fixed-strength, same-jump realization and its stated perturbation certificate, not the general acceleration principle or the first cubic law.

Sections~\ref{sec:support}--\ref{sec:slowdown} establish the support threshold and the nonlinear reversible obstruction. Sections~\ref{sec:construct}--\ref{sec:rounding} construct the jump and analyze its coherent and perturbed dynamics. The appendices provide the proofs; Section~\ref{sec:formal} distinguishes analytic results from the selected formal and computational evidence. No efficient synthesis algorithm, worst-initial-state trace-distance mixing bound, or matching fast nonlinear reversible construction is claimed.

\section{Model, symmetry, and resources}\label{sec:model}
Consider $n\ge1$ spins with open-chain Hamiltonian
\begin{equation}\label{eq:H}
H=-\frac12\left(\sum_{j=1}^n h_jZ_j+\sum_{j=1}^{n-1}g_jX_jX_{j+1}\right).
\end{equation}
Every field $h_j$ and every existing bond $g_j$ is a nonzero real number. Fix a finite real $\beta\ne0$ and let $\rho=e^{-\beta H}/\Tr e^{-\beta H}$. Negative $\beta$ is permitted in this finite-dimensional model. We use Heisenberg generators
\begin{equation}\label{eq:GKSL}
\cL(A)=i[G,A]+\sum_\alpha\left(B_\alpha^\dagger A B_\alpha-\tfrac12\{B_\alpha^\dagger B_\alpha,A\}\right).
\end{equation}
The coherent operator $G=G^\dagger$ is not required to have the same support as the jumps. We call a generator primitive when it has a unique faithful stationary density and its Schr\"odinger evolution converges to that density from every initial density.

For a spin interval $I$, let $\cA_I$ be its full matrix algebra, tensored with identity outside $I$. Define the vector space
\begin{equation}\label{eq:SR}
\cS_R=\sum_{I:\,|I|\le R}\cA_I,\qquad 1\le R\le n.
\end{equation}
A sum of interval algebras is not the algebra on their union. For example, on three spins $X_1X_3\in\cA_{[1,3]}$ but $X_1X_3\notin\cA_{[1,2]}+\cA_{[2,3]}$: its Pauli string is orthogonal to both summands. Our locality hypothesis is the existence of a representation in which \emph{each} $B_\alpha$ belongs to one specified $\cA_I$.

The KMS inner product and thermal maps are
\begin{equation}\label{eq:KMSmaps}
\begin{aligned}
\ip{A}{B}&=\Tr(\rho^{1/2}A^\dagger\rho^{1/2}B),\\
\T(A)&=\rho^{1/2}A\rho^{-1/2},\qquad \J(A)=\T(A^\dagger),\\
\mathscr D&=\log\T=-\tfrac\beta2\ad_H.
\end{aligned}
\end{equation}
We call $\cL$ \emph{strictly KMS symmetric} when it is self-adjoint for this inner product. Such a generator leaves $\rho$ stationary. A term $i\kappa[H,\cdot]$ is KMS skew-adjoint and also leaves $\rho$ stationary, but is excluded from strict symmetry. We state this decomposition explicitly rather than relying on conventions for the phrase ``detailed balance up to a Hamiltonian.''

Write $\tau=2^{-n}\Tr$. We center the jumps by $\tau(B_\alpha)=0$, absorbing the associated Hamiltonian change into $G$, and measure noise strength by
\begin{equation}\label{eq:strength}
Q=\sum_\alpha B_\alpha^\dagger B_\alpha,\qquad
\Gamma=\tau(Q),\qquad
\Gamma_{\rm op}=\sum_\alpha\norm{B_\alpha}^2.
\end{equation}
Here and below an unqualified matrix norm is the operator norm. Isometric changes of a centered jump representation preserve $Q$ and $\Gamma$, but need not preserve individual supports or $\Gamma_{\rm op}$. A polynomial bound on $\Gamma$ is not in general a polynomial bound on $\Gamma_{\rm op}$.

The KMS structure theorem makes the centered minimal noise space invariant under $\J$~\cite[Theorems 15 and 18]{fagnola2010}. The positive noise covariance places every original jump in that space, even when the original representation is redundant. The cited special representations use $\rho$-centering; subtracting ordinary traces gives the convention here, since $\tau(\J(A))=\overline{\tau(A)}$. This changes neither interval support nor the argument modulo identity. Thus, if $\cS$ is the sum of the allowed interval algebras,
\begin{equation}\label{eq:necessaryreturn}
B_\alpha\in\cA_{I_\alpha}\cap\T(\cS).
\end{equation}
This is a necessary linear condition, not a characterization of the positive cone of realizable local covariances. The latter is a \emph{sum of block-local positive cones}. We never replace it by the larger cone of all positive matrices supported on $\cS$.

In a centered strictly KMS representation, the coherent completion, up to an irrelevant scalar, is the established formula~\cite[Theorem 10]{ding2025}
\begin{equation}\label{eq:completion}
G=-\frac i2\tanh(\mathscr D/2)Q
  =\frac i2\tanh(\beta\ad_H/4)Q.
\end{equation}
In particular, a $\J$-fixed jump satisfies $\rho^{1/2}B^\dagger=B\rho^{1/2}$ and, with \eqref{eq:completion}, gives a strictly KMS generator. Neither this formula nor this general construction principle is a new result here.

For a strictly KMS generator define the gap by
\begin{equation}\label{eq:gap}
\Delta=\inf_{A\perp_\rho\Id,\ A\ne0}
\frac{-\ip{A}{\cL(A)}}{\ip{A}{A}}.
\end{equation}
A nonscalar fixed observable therefore gives $\Delta=0$; additional zero modes are not discarded. For the primitive, not necessarily self-adjoint, quadratic generators constructed below, $\Delta$ denotes the least positive decay rate $\min_{\lambda\in\spec\cL\setminus\{0\}}(-\Re\lambda)$, with uniqueness and relaxation justified separately by the quasi-free spectrum theorem.

The left Jordan--Wigner Majoranas are
\begin{equation}\label{eq:majoranas}
c_{2j-1}=Z_1\cdots Z_{j-1}X_j,\quad
c_{2j}=Z_1\cdots Z_{j-1}Y_j,
\end{equation}
with $\{c_a,c_b\}=2\delta_{ab}\Id$. Put $N=2n$, $c(u)=\sum_a u_ac_a$, and $w_{2j-1}=h_j$, $w_{2j}=g_j$. Then
\begin{equation}\label{eq:thermalC}
\begin{aligned}
H&=\frac i2\sum_{a=1}^{N-1}w_ac_ac_{a+1},\qquad \T(c(u))=c(M_\beta u),\\
M_\beta&=e^C,\quad C_{a,a+1}=-\frac{i\beta w_a}{2},\quad
C_{a+1,a}=\frac{i\beta w_a}{2}.
\end{aligned}
\end{equation}
Thus $C=C^\dagger=-C^{\mathsf T}$, $M_\beta^{\mathsf T}M_\beta=I$, and $\overline{M_\beta}=M_\beta^{-1}$. The thermal bandwidth parameter is $a=\norm C$. For the uniform chain $h_j=g_j=1$, $a\le|\beta|$ independently of $n$.

%% file: sections/02_support_slowdown.tex
\section{The exact support threshold}\label{sec:support}
\begin{theorem}[Support into the entire local-sum space]\label{thm:support}
For the Hamiltonian \eqref{eq:H}, let $X$ be any interval of length $r$, and let $1\le R\le n$. At every finite real $\beta\ne0$,
\begin{equation}\label{eq:sharpreturn}
\cA_X\cap\T^{-1}(\cS_R)=\C\Id
\quad\Longleftrightarrow\quad r+R\le n.
\end{equation}
If $r+R>n$, then for every interval $Y$ of length $R$ there is a nonzero traceless quadratic operator $A\in\cA_X$ with $\T(A)\in\cA_Y$. The operator need not be Hermitian.
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/support_boundary.pdf}
\caption{The exact support boundary in Theorem~\ref{thm:support}, illustrated for $n=12$. Each cell represents integer interval lengths $r,R$. Below and on $r+R=n$, only scalar inputs return into the entire $R$-interval sum; above it, nonzero traceless quadratic returns exist. The diagram illustrates the theorem, not computed ranks, and does not by itself assert primitivity.}\label{fig:support}
\end{figure}

This theorem is not restricted to linear Majorana inputs or to return into the input interval. Its necessity covers all Clifford grades and all complex coefficients. The main geometric input is that every square minor of $M_\beta$ is nonzero. Diagonal phase and sign changes turn $C$ into a real Jacobi matrix with positive off-diagonal entries; Schwarz's total-positivity theorem then applies to its exponential~\cite[Theorem 3]{schwarz1970}. On grade $k$, Gibbs-root conjugation acts by $\bigwedge^kM_\beta$.

The spatial step requires more than this one-particle rank statement. For even grades, forbidden long output strings give a sweep of contraction constraints that kills every nonconstant input tensor. For odd grades, a local spin operator includes its full Jordan--Wigner prefix. A shifted-prefix output block has an invertible Schur complement, again forcing the input to vanish. These two arguments, with the sharpness construction, are given in Appendix~\ref{app:support}.

\begin{corollary}[Noise and primitive existence]\label{cor:threshold}
A strictly KMS generator for \eqref{eq:H} with individually interval-supported jumps of length at most $R$ has no nonzero centered noise when $2R\le n$. The same absence of noise holds when a KMS-skew Hamiltonian term is allowed in addition to a strictly KMS generator. Conversely, primitive strictly KMS dynamics with such jumps exist whenever $2R>n$, allowing unrestricted support for the coherent completion. A single linear Majorana jump on the first $\lfloor n/2\rfloor+1$ spins suffices.
\end{corollary}

Indeed, $\J(B_\alpha)\in\cS_R$ and $B_\alpha^\dagger\in\cA_{I_\alpha}$ permit application of Theorem~\ref{thm:support} to every original jump. The construction in Section~\ref{sec:construct} proves the converse and primitivity. Above the threshold, the quadratic returns in Theorem~\ref{thm:support} also yield nonzero strictly KMS noise on any prescribed $R$-site interval, by taking a nonzero $\J$-fixed combination. That even-noise construction preserves global parity and does \emph{not} by itself prove primitivity. Boundary-supported odd noise is what supplies the primitive construction.

There is a useful finite-dimensional interacting consequence, but its quantifiers are weaker. For each fixed $n,r,R,\beta$ with $r+R\le n$, the scalar-return conclusion is generic in the real coefficient space of nearest-neighbor Pauli Hamiltonians: an open dense full-measure set has this property. The proof transfers a nonzero real-analytic rank minor from the Ising witness. This does not identify a uniform conditioning constant, an explicit interacting all-size family, or a converse construction for generic interacting Hamiltonians.

\subsection{Exact support is not a uniform robustness statement}\label{sec:leakage}
The threshold is an exact, algebraic statement, not a uniform lower bound on leakage. A bond may approach zero while remaining nonzero, and the forbidden-output map can become arbitrarily ill-conditioned. Appendix~\ref{app:leakage} gives a quantitative KMS-reversal-defect bound for a specified allowed space containing the original jumps. It does not supply a coupling-uniform robustness theorem or a stationary-state error bound. The coefficient stability in Section~\ref{sec:rounding} instead concerns the particular constructed uniform-chain family.

\section{Reversible relaxation beyond the threshold}\label{sec:slowdown}
The existence threshold leaves a substantial speed constraint even when nonlinearity and several support locations are allowed.

\begin{theorem}[Any fixed number of near-minimal intervals]\label{thm:fixedblocks}
Fix a number $K$ of allowed intervals. For chains \eqref{eq:H} with $a\le a_*$ and a polynomial bound on $\Gamma$, every strictly KMS generator having an original jump representation on at most $K$ intervals of maximum length $R=\lfloor n/2\rfloor+O(1)$ satisfies
\begin{equation}\label{eq:fixedK}
\Delta\le\operatorname{poly}(n)e^{-c_K n}
\end{equation}
for all sufficiently large $n$, with $c_K>0$ depending on the fixed bandwidth, block-count, and support-excess bounds. Interval locations may vary with $n$ and their union may cover the chain.
\end{theorem}

Here $K$ counts allowed spatial intervals, not jump operators. There is no bound on the number of channels within an interval beyond the total-strength assumption. The conclusion is an upper bound on the full KMS variational gap, with zero included for nonprimitive generators.

\subsection{The nonlinear mechanism}
We first isolate a modal statement, then convert spatial return constraints into its hypotheses. Let $P=Z_1\cdots Z_n$ be global parity, and let $\Cl(E_\C)$ denote the Clifford algebra generated by the complexification of a real Majorana subspace $E\subset\R^N$.

\begin{theorem}[Nonlinear modal bottleneck]\label{thm:modal}
Let a strictly KMS generator for a faithful quadratic Gibbs state, with $a=\norm C>0$, have centered jumps in
\begin{equation}\label{eq:modalalgebra}
\Cl(E_\C)+P\Cl(E_\C),\qquad \dim_\R E=q>0.
\end{equation}
If an integer $m\ge1$ satisfies $qm\le N-2$, then
\begin{equation}\label{eq:modalbound}
\Delta\le4e^a\cosh(a)\norm Q F_m(a),
\end{equation}
where
\begin{equation}\label{eq:Fm}
F_m(a)=\frac{e^{-m}}{\pi m}
 +\frac1\pi\log\coth\!\left(\frac{\pi m}{2e^2a}\right).
\end{equation}
No quasi-free closure of the \emph{generator} is assumed.
\end{theorem}

The proof chooses a quadratic observable from the complement of the real Krylov space generated by $E$. Its dissipative part vanishes exactly. The remaining action comes from the coherent completion \eqref{eq:completion}, which is retained through an integral representation of $\tanh$. A unitary Taylor remainder bounds its coupling to the noise. The resulting even observable has a thermal variance bounded below in terms of $a$ alone. Appendix~\ref{app:modal} gives the argument. Mixed-parity noise need not preserve an even operator sector; the proof uses an even \emph{witness}, not an unstated even-sector gap theorem.

\subsection{A common boundary interval}
For one prefix of length $n/2<R<n$, set
\begin{equation}\label{eq:commonparameters}
d=4R-2n,\qquad m=2(n-R)-1.
\end{equation}
Its full thermal return algebra is $\Cl(W)$, where
$W=V\cap M_\beta V$, $V=\spanop\{e_1,\ldots,e_{2R}\}$ and $\dim_\C W=d$. This algebra need not be $*$-closed. Its dimension is $2^d$, including identity: at the minimum support it is only $4$ for odd $n$ and $16$ for even $n$.

Conjugation closure embeds it into at most $d$ effective qubits, so $\norm Q\le\Gamma_{\rm op}\le2^d\Gamma$. A far-end physical witness gives the stronger spatial version
\begin{equation}\label{eq:commonbound}
\Delta\le4e^a\cosh(a)\norm QF_m(a)
\le4e^a\cosh(a)2^d\Gamma F_m(a).
\end{equation}
For any number of \emph{linear} jumps on that common block, $\Gamma_{\rm op}\le2\Gamma$, and the final factor $2^d\Gamma$ can be replaced by $2\Gamma$.

At bounded $a\le a_*<\infty$, put $c_* =\min\{1,\pi/(e^2a_*)\}$. Then $F_m(a)\le C_*e^{-c_*m}$. If $\Gamma$ is polynomially bounded and $\Delta$ is bounded below by an inverse polynomial, \eqref{eq:commonbound} forces
\begin{equation}\label{eq:commonmargin}
R\ge\left(\frac12+\frac{c_*}{4\log2+2c_*}\right)n-O(\log n).
\end{equation}
Under a separate polynomial bound on $\Gamma_{\rm op}$, or for linear jumps with polynomial $\Gamma$, it instead forces $n-R=O(\log n)$. These are necessary bounds, not optimal thresholds or sufficient constructions. The common-block conclusion is stronger than the multiblock margin below and should not be conflated with it.

\subsection{Several blocks and their original positive decomposition}
Suppose $p\ge2$ equal-length blocks have starts
\begin{equation}\label{eq:separation}
\begin{gathered}
0=s_0<s_1<\cdots<s_{p-1}=n-R,\quad n/2<R<n,\\
s_{j+1}-s_j\ge\delta:=2R-n,\qquad d=2\delta.
\end{gathered}
\end{equation}
Write $I_i=[s_i+1,s_i+R]$, let $V_i$ be its $2R$-coordinate Majorana space, and set $W_{ij}=V_i\cap M_\beta V_j$. Each $W_{ij}$ has dimension $d$. An interval-path exterior identity gives the even return grades as
\begin{equation}\label{eq:evengrades}
\left(\cA_{I_i}\cap\T\sum_j\cA_{I_j}\right)_k
=\bigoplus_j\bigwedge^k W_{ij},\quad k\ge2\text{ even}.
\end{equation}
The subscript $k$ denotes the Clifford grade under the Majorana/exterior-vector-space identification. The separator condition is essential to this identity; exterior powers do not distribute over arbitrary sums of three subspaces.

Odd grades impose a further physical constraint. A strictly interior interval has no nonzero parity-odd return into the sum of \emph{all proper} interval algebras. Thus a primitive generator with only proper-interval jumps must have an odd component on a boundary-touching jump. At the left boundary the odd returns are $\bigwedge^kW_{00}$. At the right boundary they are reflected: in left Jordan--Wigner coordinates they carry a global parity factor. Appendix~\ref{app:oddreturns} keeps this factor explicitly.

These statements constrain the original local jumps, not a support-destroying diagonalization of their noise covariance. They imply $\norm Q\le2^{pd}\Gamma$ and a real modal space of dimension at most $2p^2d$. Consequently, whenever
$m=\lfloor(2n-2)/(2p^2d)\rfloor\ge1$,
\begin{equation}\label{eq:multibound}
\Delta\le4e^a\cosh(a)2^{pd}\Gamma F_m(a).
\end{equation}
The factor $2^{pd}\Gamma$ may be replaced by $\norm Q$ or the original representation's $\Gamma_{\rm op}$.

\paragraph{From separated blocks to Theorem~\ref{thm:fixedblocks}.} To remove the separator condition, pad the intervals to length $R$ and add the two unused boundary intervals. Merge adjacent blocks whose start separation is less than $\delta$. Each merge reduces their number and multiplies $\delta$ by less than three. After at most $K+1$ merges, the enlarged family is separated with $\delta'\le3^{K+1}\delta$, unless it covers the whole chain. The latter outcome is impossible for large $n$ at bounded $\delta$. This enlarges allowed supports without changing a single physical jump, $Q$, or $\Gamma$.

More generally, at fixed $K$, an inverse-polynomial gap requires $R-n/2=\Omega_K(\sqrt n)$ under polynomial $\Gamma$, or $\Omega_K(n/\log n)$ under polynomial $\Gamma_{\rm op}$. For \emph{separated} growing families at minimum support, \eqref{eq:multibound} requires $p=\Omega(n^{1/3})$ or $p=\Omega(\sqrt{n/\log n})$, respectively. The arbitrary-placement coarsening has constants exponential in $K$ and does not justify these growing-$p$ claims for clustered layouts.

%% file: sections/03_construction_acceleration.tex
\section{One exactly supported thermal jump}\label{sec:construct}
We next construct the jump used for both the primitive existence statement and the coherent comparison. This part uses the simple paired spectrum of the Jacobi matrix $C$, but does not yet require uniform couplings.

\begin{proposition}[Thermal interpolation]\label{prop:polynomial}
For the nonzero open-chain weights in \eqref{eq:thermalC}, there is a real polynomial $f$ of degree at most $n$ satisfying
\begin{equation}\label{eq:thermalpoly}
f(\lambda)=e^\lambda f(-\lambda)>0
\quad(\lambda\in\spec C).
\end{equation}
It can be written as $f(x)=P_0(x^2)+xQ_0(x^2)$, with
\begin{equation}\label{eq:Penvelope}
P_0(0)=1,\qquad 1\le P_0(z)\le e^{z/8}\quad(0\le z\le a^2).
\end{equation}
The vector and jump
\begin{equation}\label{eq:explicitjump}
u=\frac{f(C)e_1}{\norm{f(C)e_1}},\qquad B=c(u)
\end{equation}
satisfy $u=M_\beta\bar u$, $\tau(B^\dagger B)=1$, and $u_j=0$ for $j>n+1$. The jump is supported on the first $R_*:=\lfloor n/2\rfloor+1$ spins and has a nonzero component in every eigenmode of $C$.
\end{proposition}

The construction is a positive interpolation argument, not a claim of a new quadrature method. Let the positive eigenvalues of $C$ be $\lambda_1,\ldots,\lambda_n$, put $z_j=\lambda_j^2$, and use the Stieltjes representation
\begin{equation}\label{eq:Stieltjes}
\begin{aligned}
h(z)&=\frac{\tanh(\sqrt z/2)}{\sqrt z}
      =\int\frac{d\nu(t)}{1+tz},\\
\nu&=\sum_{\ell\ge0}4t_\ell\delta_{t_\ell},\qquad
 t_\ell=\frac1{\pi^2(2\ell+1)^2}.
\end{aligned}
\end{equation}
Positive Gaussian quadrature for $d\nu(t)/\prod_j(1+tz_j)$, or Gauss--Radau quadrature with the endpoint zero when $n$ is odd, produces $Q_0(z_j)/P_0(z_j)=h(z_j)$. Such positive rational quadrature and interpolation are classical; Alahmadi, Prani\'c, and Reichel provide a useful matrix-functional treatment~\cite{alahmadi2022}. Here the sum of the positive quadrature nodes is at most $\sum_\ell t_\ell=1/8$, giving \eqref{eq:Penvelope}. Appendix~\ref{app:poly} supplies the degree count and positivity proof.

Because $C$ is tridiagonal, a degree-$n$ polynomial applied to $e_1$ has no coordinate beyond $n+1$. This is an exact algebraic support statement, not a truncation of a filtered operator. The positive values in \eqref{eq:thermalpoly}, together with nonvanishing boundary components of Jacobi eigenvectors, ensure that no thermal mode is omitted.

\subsection{Rate matrix and the full spin spectrum}\label{sec:rates}
For linear $\J$-fixed jumps $B_\alpha=c(u_\alpha)$, set $S=\sum_\alpha u_\alpha u_\alpha^\dagger$ and $\Gamma=\tr S$. In an orthonormal eigenbasis of $C$, use hats for coefficient matrices, write $\lambda_j$ for its eigenvalues, and put
\begin{equation}\label{eq:rateA}
\begin{gathered}
a_j=e^{\lambda_j},\qquad d_j=a_j+a_j^{-1},\\
A_{ij}=\frac{2\sqrt{d_id_j}}{a_i+a_j}\widehat S_{ij}.
\end{gathered}
\end{equation}
Then $A\succeq0$ and $\tr A=2\Gamma$. The covariance drift is similar to $-A$. For a single jump with every modal component nonzero, the strictly positive Cauchy Gram matrix makes $A\succ0$.

Let its eigenvalues be $0<\gamma_1\le\cdots\le\gamma_N$. With the normalization \eqref{eq:majoranas}, the full spin Liouvillian spectrum consists of the negative subset sums of these rates. Thus $\Delta=\gamma_1$, while the even-sector gap is $\gamma_1+\gamma_2$ when $N\ge2$. This uses the full quasi-free spectrum theorem of Barthel and Zhang, including their odd-sector construction and allowance for Jordan blocks~\cite[Proposition 6]{barthel2022}. Covariance evolution alone would not establish the full spin gap. In particular, undressed Majoranas need not form a closed Heisenberg subspace; the parity-dressed linear sector has the transposed source drift. Appendix~\ref{app:rates} fixes that distinction.

The jump \eqref{eq:explicitjump} with completion \eqref{eq:completion} therefore has unique stationary state $\rho$ and is relaxing. Denote this strictly KMS generator by $\cL_0$.

\subsection{The reversible linear-noise bottleneck}
The same rate matrix gives an additional resource bound without a physical interval assumption. If there are $m_0$ linear jumps, let
\begin{equation}\label{eq:theta}
\theta=\tanh\!\left(\frac{\lambda_{\max}-\lambda_{\min}}4\right)<1.
\end{equation}
A displacement identity and a rank-$km_0$ approximation give, for $km_0<N$,
\begin{equation}\label{eq:linearbound}
\Delta\le\frac{2\Gamma\theta^{2k}}{N-km_0}.
\end{equation}
If $N-km_0\ge2$, the even-sector gap is at most $4\Gamma\theta^{2k}/(N-km_0)$. The decay mechanism is the established displacement/ADI mechanism for Cauchy matrices~\cite{beckermann2017}; Appendix~\ref{app:displacement} gives the short specialized identity. At bounded bandwidth and polynomial $\Gamma$, any fixed $m_0$ is exponentially slow. A polynomial gap requires $m_0=\Omega(n/\log n)$ within this linear strict-KMS class.

For the normalized one-jump construction, $\lambda_{\max}-\lambda_{\min}\le2a$. Taking $k=N-1$ yields
\begin{equation}\label{eq:strictslow}
\Delta(\eta\cL_0)\le2\eta\tanh(a/2)^{2(N-1)},\qquad \eta>0.
\end{equation}
This gives the reversible side of the comparison below.

\section{Fixed coherent strength gives a cubic gap}\label{sec:coherent}
Now specialize to $h_j=g_j=1$ in \eqref{eq:H}. Keep $\beta\ne0$, $\eta>0$, and $\kappa\ne0$ fixed independently of $n$, and use exactly the normalized jump and completion constructed above:
\begin{equation}\label{eq:accelerated}
\cL_{\eta,\kappa}=\eta\cL_0+i\kappa[H,\cdot].
\end{equation}
This generator preserves $\rho$, but is not strictly KMS symmetric. Fixed $\kappa$ means fixed local Hamiltonian coefficients, not a bound on the total operator norm $\norm{\kappa H}$, which grows at most linearly with $n$. For this jump, $\norm B^2\le2$ and $\norm G\le a\le|\beta|$, so the completion does not hide an exponentially growing strength. Its spatial support remains unrestricted. The actual jump in \eqref{eq:accelerated} is $\sqrt\eta B$, so its total normalized noise strength is $\Gamma=\eta$.

Let $\ell=N+1=2n+1$ and define
\begin{equation}\label{eq:uniformmodes}
\vartheta_j=\frac{j\pi}{\ell},\quad
\lambda_j=\beta\cos\vartheta_j,\quad
\varpi_j=\frac2\ell\sin^2\vartheta_j.
\end{equation}
The rapidity matrix is similar to the negative covariance drift and has the form
\begin{equation}\label{eq:rapidity}
\mathsf M=\eta A-i\diag(2\kappa\cos\vartheta_j).
\end{equation}
The interpolation envelope implies
\begin{equation}\label{eq:envelopeA}
e^{-|\beta|^2/4}\varpi_j\le A_{jj}
\le4e^{|\beta|^2/4}\varpi_j.
\end{equation}
The full spin gap is $\min\Re\spec\mathsf M$, by the same full-spectrum theorem, not an inference from covariance convergence alone.

\begin{theorem}[Same-jump coherent contrast]\label{thm:cubic}
Put $a_0=|\beta|$. For every $n\ge1$,
\begin{equation}\label{eq:cubiclower}
\Delta(\cL_{\eta,\kappa})\ge
\frac{4\eta e^{-a_0^2/4}}
 {\left[1+16\eta e^{a_0^2/4}(1+\pi)/|\kappa|\right]^2(2n+1)^3}.
\end{equation}
When $2n+1\ge72\eta e^{a_0^2/4}/|\kappa|$,
\begin{equation}\label{eq:cubicupper}
\Delta(\cL_{\eta,\kappa})\le
\frac{24\pi^2\eta e^{a_0^2/4}}{(2n+1)^3}.
\end{equation}
Hence the full spin gap is $\Theta(n^{-3})$ at the stated fixed parameters. With $\kappa=0$, the same jump and completion instead satisfy the exponential upper bound \eqref{eq:strictslow}.
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/same_jump_gap.pdf}
\caption{The same constructed jump at $\beta=\eta=\kappa=1$. (a) Saved finite coherent gaps are compared with the conservative analytic strict-KMS upper bound $2\tanh(1/2)^{4n-2}$ from \eqref{eq:strictslow}, using $a\le1$; the dashed curve is not a numerical strict-KMS gap. (b) The same coherent data rescaled by $(2n+1)^3$, without a fitted asymptote. Points use the saved rapidity calculations indexed with the figure data, up to a $96\times96$ matrix at $n=48$, not a full $48$-spin Liouvillian. The all-size conclusion rests on Theorem~\ref{thm:cubic}.}\label{fig:gap}
\end{figure*}

A global minimum-frequency-spacing argument would require a drive growing with $n$, because the endpoint frequency spacing is of order $n^{-2}$. The proof instead retains the sine weights in \eqref{eq:uniformmodes}. Their small endpoint values compensate for the small spacings in the relevant Schur sums. It treats the entire positive semidefinite matrix $A$, not a diagonal approximation to it.

The endpoint overlap $\varpi_1=(2/\ell)\sin^2(\pi/\ell)$ is of order $\ell^{-3}$, which identifies the natural scale of the slow boundary mode. This observation alone is not a proof: off-diagonal damping and nonnormality must still be controlled. The weighted positive-semidefinite estimate in Proposition~\ref{prop:weighted} does so for arbitrary rank. Its strip resolvent bound is also the input needed for coefficient stability; no diagonalizability or uniform eigenvector condition number is assumed.

The proof uses a weighted Schur complement followed by an endpoint Rouch\'e argument. Becker and Menegaki use closely related boundary-mode weights and resolvent reductions for harmonic networks~\cite[Sections 3.1--3.2]{becker2021}. Appendix~\ref{app:resolvent} retains the full positive damping matrix and gives all constants.

%% file: sections/04_robustness_discussion.tex
\section{Coefficient errors and stationary bias}\label{sec:rounding}
Exact coefficients are not a finite-precision implementation model. Keep $\beta\ne0$, $\eta>0$, $\kappa\ne0$ and the physical Hamiltonian $H$ fixed, and perturb the constructed coefficient vector by
\begin{equation}\label{eq:physicalerror}
\begin{gathered}
u'=u+e,\qquad \norm e\le\eps\le1,\\
e_j=0\ (j>n+1),\qquad B'=c(u').
\end{gathered}
\end{equation}
This preserves the \emph{constructed Majorana-coordinate support}. For even $n$, it is a narrower error class than arbitrary perturbations on the same $R_*$-spin interval, which has $n+2$ Majorana coordinates.

Set $Q'=B'^\dagger B'$ and recompute $G'=(i/2)\tanh(\beta\ad_H/4)Q'$, using $\eta$ times this jump/completion generator plus $i\kappa[H,\cdot]$. The result is completely positive and quasi-free. Recomputing the completion does \emph{not} restore $\J(B')=B'$; the dynamics is generally neither strictly KMS symmetric nor exactly Gibbs-preserving. Its total noise strength lies between $\eta(1-\eps)^2$ and $\eta(1+\eps)^2$.

\begin{theorem}[Supported coefficient perturbations]\label{thm:rounding}
Fix a desired trace distance $0<\zeta<1$. Let $\gamma_N$ be half the explicit lower bound in \eqref{eq:cubiclower}, and let $\eps_{\rm cert}$ be the positive quantity in \eqref{eq:epsiloncertificate}. Every perturbation \eqref{eq:physicalerror} with $\eps\le\eps_{\rm cert}$ has a unique faithful Gaussian stationary state $\rho'$ satisfying
\begin{equation}\label{eq:roundingconclusion}
\Delta'\ge\gamma_N,\qquad \tfrac12\norm{\rho'-\rho}_1\le\zeta.
\end{equation}
For fixed $\beta\ne0$, $\eta>0$, $\kappa\ne0$, and $\zeta$, a sufficiently small constant times $n^{-8}$ is a sufficient coefficient-error radius.
\end{theorem}

The certificate is explicit but conservative, not an optimal or practical precision threshold. For example, evaluating it at $n=48$, $\beta=\eta=\kappa=1$, and $\zeta=0.01$ gives approximately $6.22\times10^{-34}$; Figure~\ref{fig:certificate} shows the saved evaluations. The statement does not cover errors in $H$, independent errors in $G$, or an efficient synthesis procedure. Binary64 diagnostics outside the certificate are not certified cases.

The proof uses a strip resolvent estimate, not the gap alone, to control the stationary covariance via a Lyapunov integral. With $V_{jk}=i\Tr(\rho c_jc_k)$ for $j\ne k$ and $V_{jj}=0$, the conversion from covariance error to state error is the mixed-Gaussian bound of Bittel, Mele, Eisert, and Leone~\cite[Theorem 1, Eq.~(9)]{bittel2025}:
\begin{equation}\label{eq:Bittel}
\tfrac12\norm{\rho'-\rho}_1\le\tfrac14\norm{V'-V}_1\le\tfrac n2\norm{V'-V}.
\end{equation}
Appendix~\ref{app:perturb} states the full certificate, proves the drift and forcing bounds, and checks faithfulness.

\section{Discussion}\label{sec:discussion}
The sharp support threshold concerns the existence of exact thermal dynamics. The gap bounds show that existence and speed are distinct. At minimum support, a boundary jump can be mode-complete and primitive while coupling exceedingly weakly to some relaxation modes. Nonlinear noise on a fixed number of near-minimal intervals does not remove the strict-KMS bottleneck. The proof is not a claim that every generator with extensive jump support is slow: it retains a fixed number of blocks and an explicit strength normalization.

The coherent family illustrates a second distinction. A Gibbs-preserving Hamiltonian contribution can change relaxation without changing the jump, its support, or the target state. This is compatible with the prior coherent-acceleration and boundary-dissipation literature~\cite{li2025,shibata2020,becker2021,zhan2026}. Here $\cL_0$ is already primitive, so this is acceleration of a coercive but poorly conditioned reversible generator, not an assertion that its kernel meets a hypocoercivity hypothesis. The present cubic bound uses the uniform free-chain frequencies and a fixed nonzero temperature parameter. It is not an interacting-chain result or a bound uniform as $\beta$ tends to infinity. The completion may act throughout the chain, and fixed local Hamiltonian coefficients allow an extensive total Hamiltonian norm.

Several mathematical questions remain. The necessary support margins for fast nonlinear strict-KMS dynamics have no matching sufficient construction. The arbitrary-placement argument is intentionally limited to fixed block count; clustered growing-block architectures are not classified. The generic interacting support statement gives neither a useful lower singular value nor an explicit all-range interacting family. A coupling-sensitive approximate-support or approximate-balance theorem would need additional conditioning hypotheses, as weak bonds show. Finally, a worst-start mixing guarantee for the coherent family requires control beyond the spectral gap and stationary perturbation estimate established here. Nonnormal relaxation can differ from the inverse spectral gap, as emphasized by Mori and Shirai~\cite{mori2020}; their examples are a warning against that inference, not evidence that this family has the same mixing behavior.

The supporting deferred-findings note records results outside this article; none are used to enlarge its Ising or uniform-chain claims.

\section{Formal and computational evidence}\label{sec:formal}
The supplied Lean development verifies a \emph{selected one-jump existence construction}, not this entire paper and not the interpolation polynomial of Proposition~\ref{prop:polynomial}. For the same actual boundary-supported spin jump and completion, its joined theorem establishes Gibbs stationarity, KMS symmetry, a scalar fixed kernel, a unique normalized stationary Gibbs density, and a nonzero complex eigenmatrix with a positive slow rate satisfying the one-jump version of \eqref{eq:linearbound}. Separate coefficient results cover positivity, displacement tails, compression, and thermal width; they are not a formal many-jump spin-spectrum theorem.

The sharp arbitrary-operator support necessity, generic interacting consequence, nonlinear and multiblock bounds, interpolation, cubic gap, and perturbation certificate are analytic results proved in Appendices~\ref{app:support}--\ref{app:perturb}. The full subset-sum spectrum, full spin gap, even-sector formula, and relaxation also use the published quasi-free theory~\cite[Propositions 5 and 6]{barthel2022}. They are not claimed as Lean-verified consequences of stationary-state uniqueness alone.

The computational package contains finite matrix diagnostics, literal small-spin comparisons, high-precision rounding examples, and saved figure data. These checks are not all-size proofs or interval-arithmetic certificates. In particular, the $n=48$ example uses a $96\times96$ rapidity matrix, not a $48$-spin Liouvillian; sampled resolvent maxima are not certified suprema. Fresh review replays are separated from the historical outputs. The scope note identifies the accepted declaration and cold-build receipt, records the historical audit counts, and explains the missing environment components for a clean-machine Lean reproduction. No fresh Lean compiler run is claimed in this revision.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden conceived and directed the AbPh research program at EQP AI, engineered its prototype orchestration and controls, and supervised research, criticism, repair, formalization, and publication preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism, and writing. The resulting manuscript is not represented as a set of derivations personally performed in full by the named author.

Repeated internal analytic, critic, blind-review, and scoped formal passes were part of the workflow. These are internal research controls, not external human peer review or independent mathematical endorsement. The analytic results outside the supplied formal scope remain subject to publication review. The present AI scientific review reorganized the retained findings, corrected an omitted hypothesis in the leakage statement, updated literature pointers, and replayed the supplied finite checks. It did not add a scientific strengthening to the theorem set. Neither this review nor the internal passes constitute external human peer review.

\section*{Acknowledgments and availability}
The author thanks the researchers cited at each point of mathematical dependence, and the contributors to Lean and mathlib. Their work supplies essential structure, spectral, quadrature, and stability tools. Citation does not imply participation, agreement, or endorsement. EQP AI supported the research program and manuscript preparation.

The review package contains editable sources, a claim-to-evidence map, a comparison-manuscript version index, computational scripts and fresh replay outputs, formal-scope notes, and the unchanged cumulative evidence archive. The local review packet also preserves comparison full texts with a source/version index for reuse. No public archive identifier has been assigned. Before submission, the author must deposit a versioned reproducibility package and supply the missing pinned environment needed for the historical Lean development; the review package records these outstanding release steps.

%% file: sections/A_support_proof.tex
\section{The exact support theorem}\label{app:support}
This appendix proves Theorem~\ref{thm:support}. Write $M=M_\beta$. A diagonal phase gauge turns $C$ into a real symmetric Jacobi matrix with nonzero off-diagonal entries. A diagonal sign gauge, chosen successively along the open path, makes every off-diagonal entry positive. The exponential of a positive-time irreducible Jacobi matrix has every ordered square minor positive~\cite[Theorem 3]{schwarz1970}. One way to see this is to take its additive exterior compounds: their off-diagonal entries describe positive nearest-neighbor hops of ordered particles on a path, whose configuration graph is connected. Exponentiation therefore gives strictly positive entries in every compound. Undoing the diagonal gauges shows that
\begin{equation}\label{eq:allminors}
\det M_{J,I}\ne0\qquad(|I|=|J|).
\end{equation}
The same statement holds for $M^{-1}$. Only nonvanishing, not the signs of operator-space minors, is used below.

For an ordered index set $I$, let $c_I$ be the product of its Majoranas. The complex orthogonality $M^{\mathsf T}M=I$ gives
\begin{equation}\label{eq:exterioraction}
\T(c_I)=\sum_{|J|=|I|}\det M_{J,I}\,c_J.
\end{equation}
There are no lower-degree contractions. This formula acts on arbitrary exterior tensors, not merely decomposable ones.

\subsection{Elimination of every nonconstant even grade}
Fix $X=[b,b+r-1]$, put $q=2r$, and let $U=\{2b-1,\ldots,2b+2r-2\}$. The parity-even local sector is spanned by $c_I$ with even $I\subset U$. Fix an even $k\ge2$ and an arbitrary input tensor $\omega\in\bigwedge^k\C^q$. Let $\ell_j=M_{j,U}$ be the $j$th row restricted to $U$. Any $q$ distinct rows form a basis of the dual space by \eqref{eq:allminors}.

Assume $r+R\le n$. For $s=1,\ldots,r$, set
\begin{equation}
E_s=\{1,\ldots,2s-2\},\qquad
F_s=\{2(R+s)-1,\ldots,2(R+r)\}.
\end{equation}
These sets are disjoint and have total size $q$. For $i=2s-1,2s$ and any $(k-1)$-subset $J\subset F_s$, the output $c_{\{i\}\cup J}$ is forbidden by $\cS_R$: its first occupied spin is $s$, its last occupied spin is at least $s+R$, and both endpoints have a nonidentity Pauli factor. A pair of Majoranas at the last occupied site gives $Z$, not identity. Thus return into $\cS_R$ implies
\begin{equation}\label{eq:contractionrows}
(\ell_i\wedge\ell_{j_1}\wedge\cdots\wedge\ell_{j_{k-1}})(\omega)=0.
\end{equation}
Let $W_s=\bigcap_{j\in E_s}\ker\ell_j$. Inductively $\omega\in\bigwedge^kW_s$, beginning with $W_1=\C^q$. The restrictions of the rows indexed by $F_s$ form a basis of $W_s^*$, since the $q$ rows in $E_s\cup F_s$ are independent. Equation~\eqref{eq:contractionrows} therefore kills every coordinate of both contractions $\iota_{\ell_{2s-1}}\omega$ and $\iota_{\ell_{2s}}\omega$. For a covector $\ell$,
\begin{equation}
\ker\!\left(\iota_\ell:\bigwedge^kW\longrightarrow\bigwedge^{k-1}W\right)
=\bigwedge^k(W\cap\ker\ell).
\end{equation}
This follows by adjoining one vector to $\ker\ell$ when the restriction is nonzero. Hence $\omega\in\bigwedge^kW_{s+1}$. If $\dim W_s<k$, it is already zero. At the end $W_{r+1}=0$, because the first $q$ rows are independent. Every nonconstant even grade vanishes.

\subsection{Odd grades and the shifted Jordan--Wigner prefix}
An odd spin operator on $X$ has basis elements $c_{P_0\cup I}$, where $P_0=\{1,\ldots,2b-2\}$ and $I\subset U$ is odd. The complete prefix is essential: replacing these operators by odd Majoranas in $U$ would change physical support.

If $X$ touches the right boundary, reflect the chain and use the Jordan--Wigner convention from that end. Otherwise $b\le n-r$. In this orientation put
\begin{equation}
Q_0=\{3,\ldots,2b\},\qquad Y_0=\{2(n-r)+1,\ldots,2n\}.
\end{equation}
The first set is empty when $b=1$; $|Q_0|=|P_0|$, and $Q_0\cap Y_0=\varnothing$. Select all outputs $c_{Q_0\cup J}$ with $J\subset Y_0$ odd. Each is forbidden: the full Clifford degree is odd and the first Majorana pair is absent, giving $Z$ on spin 1, whereas the last occupied spin is at least $n-r+1\ge R+1$.

Let
\begin{equation}
d_0=\det M_{Q_0,P_0},\qquad
B_0=M_{Y_0,U}-M_{Y_0,P_0}M_{Q_0,P_0}^{-1}M_{Q_0,U}.
\end{equation}
Use $d_0=1$ and $B_0=M_{Y_0,U}$ for empty prefixes. Total nonsingularity and the Schur determinant identity give
\begin{equation}
d_0\ne0,\quad
\det B_0=\frac{\det M_{Q_0\cup Y_0,P_0\cup U}}{d_0}\ne0,\quad
\det M_{Q_0\cup J,P_0\cup I}=d_0\det(B_0)_{J,I}.
\end{equation}
For each odd $k=|I|$, the selected coefficient block is $d_0\bigwedge^kB_0$, which is invertible. Distinct $k$ have distinct full Clifford degrees and cannot cancel. This eliminates all odd inputs. Together with the even argument, only the identity remains.

\subsection{Sharpness, noise, and genericity}
For any intervals $X,Y$ of lengths $r,R$, let $V_X,V_Y$ be their coordinate Majorana spaces. The rectangular matrix $M_{Y^c,X}$ has maximal rank by \eqref{eq:allminors}, so
\begin{equation}\label{eq:intersectiondimension}
\dim(V_X\cap M^{-1}V_Y)=\max\{0,2(r+R-n)\}.
\end{equation}
If $r+R>n$, choose independent $u,v$ in this intersection. The exterior tensor $u\wedge v$ gives a nonzero traceless quadratic operator supported on $X$, and \eqref{eq:exterioraction} carries it to an operator supported on $Y$. It need not be Hermitian. At even grade $k$, return into this \emph{single} algebra has dimension $\binom{\max\{0,2(r+R-n)\}}{k}$, by the elementary identity $\bigwedge^kA\cap\bigwedge^kB=\bigwedge^k(A\cap B)$. This is not a dimension formula for return into the larger sum $\cS_R$.

For clarity, the use of a minimal noise space does not require a local minimal jump basis. In a traceless Hilbert--Schmidt operator basis, the positive noise covariance is $\sum_\alpha |B_\alpha\rangle\!\rangle\langle\!\langle B_\alpha|$. Its range is the span of all original jumps, including in a redundant representation: its kernel consists exactly of vectors orthogonal to every $B_\alpha$. An isometric minimal representation has this same range. KMS invariance of that space therefore constrains each original local jump. In particular, invariance under $\J$ gives $\T(B_\alpha^\dagger)\in\cS_R$ for each original jump. If $2R\le n$, the theorem makes every centered jump zero. The conclusion is unchanged if a Gibbs-commuting Hamiltonian derivation is allowed in the detailed-balance convention: it cannot supply dissipation or primitivity. Under strict KMS symmetry the remaining derivation is zero. Above half-chain length, Proposition~\ref{prop:polynomial} and the positive rate matrix give the primitive boundary construction, proving Corollary~\ref{cor:threshold}.

A separate, weaker existence statement holds on any prescribed interval above half-chain length. Its quadratic return space is nonzero and invariant under the antilinear involution $\J$. For nonzero $A$ in it, at least one of $A+\J(A)$ and $i(A-\J(A))$ is a nonzero $\J$-fixed quadratic jump. The known completion gives nonzero strictly KMS noise. Such even noise need not be primitive.

Finally, fix $n,r,R,\beta$ with $r+R\le n$. In a Pauli basis, the forbidden-output map from traceless $\cA_X$ depends real-analytically on all real nearest-neighbor Pauli Hamiltonian coefficients. The proved Ising case supplies a nonzero maximal-rank minor for each $X$. Each minor's zero set has empty interior and measure zero; there are only finitely many intervals. Intersecting the complementary sets proves the generic interacting consequence stated in the main text. The parameters are fixed before choosing this set. No uniform lower singular value follows.

%% file: sections/B_nonlinear_proof.tex
\section{Nonlinear witnesses and interval geometry}\label{app:modal}
\subsection{A quadratic witness without Gaussian closure}
We prove Theorem~\ref{thm:modal} with $a=\norm C>0$. The matrix $iC$ is real skew-symmetric. The real Krylov space
\begin{equation}
E_m=\spanop_\R\{(iC)^jE:0\le j<m\}
\end{equation}
has dimension at most $qm\le N-2$. Choose real orthonormal $u,v\in E_m^\perp$ and set $O=ic(u)c(v)$. Then $O=O^\dagger$, $O^2=\Id$, and $O$ commutes with $\Cl(E_\C)+P\Cl(E_\C)$ and its adjoint space. The dissipative part of $\cL(O)$ is zero, so $\cL(O)=i[G,O]$.

Let $O_0=O-\Tr(\rho O)\Id$. A real orthogonal normal form for the quadratic Hamiltonian gives thermal covariance norm at most $\tanh a$, hence $\Tr(\rho O_0^2)\ge\sech^2a$. The scalar-plus-quadratic space is invariant under $\mathscr D$, with spectrum in $[-2a,2a]$. In energy matrix units the ratio of KMS to GNS weights is an eigenvalue of $\T$. Consequently
\begin{equation}\label{eq:varianceappendix}
\norm{O_0}_\rho^2\ge e^{-2a}\sech^2a,
\qquad
\Delta\le e^a\cosh a\,\norm{\cL(O)}.
\end{equation}
The second estimate uses the KMS variational principle, Cauchy--Schwarz, and $\norm A_\rho=\norm{\rho^{1/4}A\rho^{1/4}}_2\le\norm A$. It applies to the full generator, including mixed-parity nonlinear noise.

For $\tau_t=e^{it\mathscr D}$, the one-particle propagator $e^{itC}$ is real orthogonal. Krylov orthogonality kills the first $m$ Taylor coefficients of $P_Ee^{\pm itC}u$ and $P_Ee^{\pm itC}v$. The integral remainder contains a unitary exponential, giving
\begin{equation}
\norm{P_Ee^{\pm itC}u},\ \norm{P_Ee^{\pm itC}v}
\le\delta_m(t):=\min\{1,(a|t|)^m/m!\}.
\end{equation}
Remove these $E$-components and form the product $O_\perp(t)$ from the two projected vectors. It is even and commutes with all original jumps and their adjoints. The projected vectors need not remain orthogonal; a possible scalar component causes no difficulty. Telescoping the two factors gives
\begin{equation}
\norm{\tau_{-t}O-O_\perp(t)}\le2\delta_m(t),\qquad
\norm{[\tau_tQ,O]}\le4\norm Q\delta_m(t).
\end{equation}
The standard filter identity
\begin{equation}
\tanh(x/2)=2\int_0^\infty\frac{\sin(tx)}{\sinh(\pi t)}\,dt
\end{equation}
turns the completion into $G=-i\int_0^\infty\sin(t\mathscr D)Q/\sinh(\pi t)\,dt$. The sine cancels the apparent singularity at zero. Thus
\begin{equation}
\norm{\cL(O)}\le4\norm Q\int_0^\infty\frac{\delta_m(t)}{\sinh(\pi t)}\,dt
\le4\norm Q F_m(a).
\end{equation}
For the last step split at $t_0=m/(e^2a)$, use $m!\ge(m/e)^m$ and $\sinh(\pi t)\ge\pi t$ below $t_0$, and integrate $1/\sinh(\pi t)$ exactly above it. The two terms are $e^{-m}/(\pi m)$ and $\pi^{-1}\log\coth(\pi m/(2e^2a))$. Equation~\eqref{eq:varianceappendix} proves the theorem. This use of analytic filtering and finite propagation is consistent with the thermal-filter constructions in Refs.~\cite{chen2025,ding2025}; the present witness retains the full required completion.

\subsection{Common-block return algebra and the stronger spatial witness}
For a prefix, the physical algebra is exactly $\Cl(V)$ with no missing Jordan--Wigner string. Thermal conjugation preserves grades and maps it to $\Cl(MV)$. The identity
$\bigwedge^kV\cap\bigwedge^kMV=\bigwedge^k(V\cap MV)$, together with the Clifford PBW vector-space identification, proves
\begin{equation}
\cA_X\cap\T\cA_X=\Cl(W),\qquad W=V\cap MV,\quad \dim W=d=4R-2n.
\end{equation}
No nondegeneracy of the bilinear form on $W$ or $*$-closure of $\Cl(W)$ is required. The conjugation-closed space $W+\bar W$ has complex dimension at most $2d$ and is the complexification of a real Majorana space. A unitarily implementable real Majorana rotation embeds its Clifford algebra into at most $d$ qubits. The normalized trace therefore gives
\begin{equation}
\norm B^2\le2^d\tau(B^\dagger B),\qquad
\norm Q\le\Gamma_{\rm op}\le2^d\Gamma.
\end{equation}
For a linear jump, $\norm{c(u)}\le\norm{\Re u}+\norm{\Im u}\le\sqrt2\norm u$, so $\Gamma_{\rm op}\le2\Gamma$ instead.

The physical far-end witness $O=ic_{N-1}c_N=-Z_n$ commutes with all jumps on a proper prefix. Tridiagonality gives $P_VC^je_{N-1}=P_VC^je_N=0$ for $j<m=2(n-R)-1$. The preceding filter argument then applies with this $m$, without paying the modal-dimension factor. This proves \eqref{eq:commonbound}. For bounded $a\le a_*$, expansion of $\log\coth(x/2)=2\sum_{r\ge0}e^{-(2r+1)x}/(2r+1)$ gives $F_m(a)\le C_*e^{-c_*m}$. Writing $R=n/2+u$ yields $d=4u$, $m=n-2u-1$; taking logarithms proves \eqref{eq:commonmargin}. Replacing $2^d\Gamma$ by polynomial $\Gamma_{\rm op}$ gives $n-R=O(\log n)$.

\subsection{Exterior sums with interval separators}\label{app:geometry}
We first record the elementary two-space identity. If $B+F=E_0$ and $A\cap B\cap F=0$, then for $k\ge2$,
\begin{equation}\label{eq:twoexterior}
\bigwedge^k A\cap\left(\bigwedge^k B+\bigwedge^k F\right)
=\bigwedge^k(A\cap B)\oplus\bigwedge^k(A\cap F).
\end{equation}
Indeed split $E_0=(B\cap F)\oplus B_0\oplus F_0$. Membership in the sum on the left is equivalent to vanishing of every double contraction by one covector annihilating $B$ and one annihilating $F$. Their restrictions to $A$ have common annihilator zero and therefore span $A^*$. Splitting their intersection and complementary directions eliminates all mixed degree-$k$ monomials, leaving only the two pure components on the right. The hypothesis $k\ge2$ matters: a diagonal line in a plane gives a counterexample for $k=1$.

Now let $B_0,\ldots,B_{p-1}$ be images under one invertible map of ordered, overlapping coordinate intervals, spanning $E_0$. Put $F_j=\sum_{l\ge j}B_l$. Their path geometry gives $C_j=B_j\cap F_{j+1}=B_j\cap B_{j+1}\subset B_{j+1}$. If $A\cap C_j=0$ for every separator, then
\begin{equation}\label{eq:pathexterior}
\bigwedge^k A\cap\sum_j\bigwedge^k B_j
=\bigoplus_j\bigwedge^k(A\cap B_j),\qquad k\ge2.
\end{equation}
To verify the induction, apply \eqref{eq:twoexterior} to $B_0,F_1$. Write the result as $\omega_0+\omega_{\rm rest}$ and compare with an original decomposition $\beta_0+\sum_{j\ge1}\beta_j$. Their difference $\beta_0-\omega_0$ belongs to $\bigwedge^k C_0\subset\bigwedge^kB_1$. Thus the remainder belongs to the actual sum $\sum_{j\ge1}\bigwedge^kB_j$, not merely to $\bigwedge^kF_1$. Repeat inside $F_1$. The same separators show directness of the one-particle spaces $A\cap B_j$: the first summand of any vanishing sum belongs to $A\cap C_0$ and is zero, and induction finishes. This proof does not assert an exterior-distributivity law for arbitrary subspace arrangements.

\subsection{Interior parity and boundary odd returns}\label{app:oddreturns}
Every proper interval is contained in either $[1,n-1]$ or $[2,n]$, so their algebra sum equals $\cS_{n-1}$. Let $U=\spanop(e_1,\ldots,e_{N-2})$ and $F=\spanop(e_1,e_2)$. A right-block odd tensor is divisible by the full volume of $F$; after thermal conjugation it is divisible by the volume of $MF$. Quotient the one-particle space by $MF$, using $\pi$.

For an input on $I=[u,v]$, with $2\le u\le v\le n-1$, put $A=\spanop(e_1,\ldots,e_{2v})$. Each odd input tensor lies in $\bigwedge^kA$ and is divisible by the volume of $F_I=\spanop(e_1,\ldots,e_{2(u-1)})$. Total nonsingularity gives $A\cap MF=0$, so $\pi$ is injective on $A$. Since $MF\subset MU$, the projected return condition gives
\begin{equation}
(\bigwedge^k\pi)\omega\in\bigwedge^k\pi A\cap\bigwedge^k\pi(MU)
=\bigwedge^k\pi(A\cap MU).
\end{equation}
Injectivity forces $\omega\in\bigwedge^k(A\cap MU)$. A nonzero tensor in $\bigwedge^kW$ divisible by the volume of $F_I$ requires $F_I\subset W$: any $f\in F_I\setminus W$ would have $f\wedge\omega\ne0$, contradicting divisibility. But $e_1\in F_I$ and $\spanop(e_1)\cap MU=0$ by the rectangular-minor rank formula. This contradiction proves interior odd exclusion, separately at every grade.

If every original jump is even, $Q$ and its completion are even and $P$ is a nonscalar fixed observable. Thus primitive proper-interval noise must have a boundary odd component. This conclusion concerns a physical spin representation; it does not treat a Jordan--Wigner string as local fermionic support.

For the separated family in \eqref{eq:separation}, apply \eqref{eq:pathexterior} with $A=V_i$, $B_j=MV_j$. The coordinate separator has dimension $2R-2(s_{j+1}-s_j)\le N-2R$, so total nonsingularity gives its thermal image zero intersection with $V_i$. Also $\dim(V_i\cap MV_j)=d$. This proves \eqref{eq:evengrades} and the direct sum $W_i=\bigoplus_jW_{ij}$ of dimension $pd$.

For a left-boundary input, every non-left odd output contains the common prefix of length $2s_1$. Its thermal image lies in $MV_0$ and meets $V_0$ trivially, since $s_1\le n-R$. Quotient by this image as above. It kills all non-left odd contributions and leaves exactly $\bigwedge^kW_{00}$ at odd grade $k$. Reflecting proves the right-boundary statement; in the original left convention these odd tensors are parity-twisted and have global degrees $N-k$. Interior odd terms vanish by the preceding argument. Including identity, the exact return-space dimension for each input block is therefore
\begin{equation}
1+p(2^{d-1}-1)+
\begin{cases}2^{d-1},&\text{boundary block},\\0,&\text{strictly interior block}.
\end{cases}
\end{equation}
This count is asserted only under the separator hypotheses.

\subsection{Strength conversion, coarsening, and asymptotics}
For an interior or left block, all original allowed jumps lie in $\Cl(W_i)$. For the right block, use reflected Hermitian generators $\widetilde c(u)=iPc(u)$, which have the same CAR and thermal action; even products differ only by phases. Conjugation closure of $W_i$ has at most $2pd$ real directions. The corresponding matrix algebra acts on at most $pd$ effective qubits, giving $\norm Q\le2^{pd}\Gamma$. Collecting the real spaces for all $p$ blocks gives one $E$ of dimension at most $2p^2d$, with every original jump in $\Cl(E_\C)+P\Cl(E_\C)$. Theorem~\ref{thm:modal} proves \eqref{eq:multibound}. No positive-cone sufficiency has been assumed.

At bounded bandwidth, polynomial $\Gamma$, and a proposed inverse-polynomial gap, taking logarithms of \eqref{eq:multibound}, including the floor in $m$, gives constants independent of $n,p,d$ such that
\begin{equation}\label{eq:dimensionnecessity}
n\le C_1p^3d^2+C_2p^2d\log n+C_3p^2d+1.
\end{equation}
When the stated floor is zero, $n-1<p^2d$ already implies this form. Polynomial $\Gamma_{\rm op}$ removes the first term. For fixed $p$ these inequalities give $d=\Omega(\sqrt n)$ or $\Omega(n/\log n)$, respectively. At minimum support $d=2$ or $4$, they give the growing separated-family lower bounds in the main text.

For arbitrary placement, first pad all intervals to length $R>n/2$ and add the two boundary intervals. Suppose two adjacent starts have gap $g<\delta=2R-n$. Replace their blocks by their envelope of length $R+g$, and enlarge every other block to that length, shifting a start to $\min(s,n-R-g)$ only when needed at the right edge. Delete duplicates. Every old block is contained in a new one, both endpoints stay covered, the count decreases, and $\delta_{\rm new}=\delta+2g<3\delta$. After at most $p-1$ merges either the family is separated or its length is $n$, with $\delta'\le3^{p-1}\delta$. If $n>3^{p-1}\delta$, the full-chain outcome is impossible. Starting from at most $K$ blocks costs at most two added blocks, so $p\le K+2$. The original jumps, their positive decomposition, $Q$, and both strength measures are unchanged. Applying the separated bound proves Theorem~\ref{thm:fixedblocks} and its fixed-$K$ support margins. If the enlargement bound is already a fixed fraction of $n$, those necessary margins hold trivially.

The admissible primitive classes are nonempty: choose quadratic $B$ in a cross-return space $\bigwedge^2W_{ij}$ and pair it with $\J(B)$ on block $j$. Their positive covariance is $\J$-invariant, although the individual rank-one covariances need not be. Add a positive multiple of the primitive boundary generator. Strict-KMS Dirichlet forms add and their kernels intersect, so the result is primitive. The slowdown theorem is not an empty-class statement.

%% file: sections/C_polynomial_rates.tex
\section{Thermal interpolation and linear relaxation rates}\label{app:poly}
\subsection{Positive interpolation with the required degree}
A Jacobi recurrence shows that the spectrum of $C$ is simple and every eigenvector has nonzero first coordinate. Its determinant is nonzero by the even-dimensional tridiagonal determinant recurrence. Since an alternating-sign diagonal conjugates $C$ to $-C$ and fixes $e_1$, the eigenvalues are $\pm\lambda_1,\ldots,\pm\lambda_n$, with $\lambda_i>0$, and the boundary spectral weights at opposite eigenvalues agree.

Use the measure $\nu$ in \eqref{eq:Stieltjes}, put $z_i=\lambda_i^2$, and define
\begin{equation}
d(t)=\prod_{i=1}^n(1+tz_i),\qquad d\mu(t)=d\nu(t)/d(t).
\end{equation}
It is a positive measure on infinitely many bounded positive atoms, accumulating at zero. If $n=2k$, its $k$-node Gaussian rule, with positive nodes $\tau_j$ and weights $\alpha_j$, is exact through degree $2k-1$. Since $d(t)/(1+tz_i)$ has that degree,
\begin{equation}
h(z_i)=\sum_{j=1}^k\frac{\alpha_jd(\tau_j)}{1+\tau_jz_i}.
\end{equation}
Let $P_0(z)=\prod_j(1+\tau_jz)$ and write the displayed rational function as $Q_0(z)/P_0(z)$. Then $\deg P_0=k$, $\deg Q_0\le k-1$, and $f(x)=P_0(x^2)+xQ_0(x^2)$ has degree at most $n$.

If $n=2k+1$, use Gauss--Radau quadrature with fixed node zero and $k$ positive nodes. It is exact through degree $2k$, giving instead
\begin{equation}
h(z_i)=\alpha_0+\sum_{j=1}^k\frac{\alpha_jd(\tau_j)}{1+\tau_jz_i}.
\end{equation}
Now $\deg Q_0\le k$, again giving $\deg f\le n$. For $k=0$, the single fixed node gives the constant interpolant $h(z_1)$.

For completeness, these are exact quadrature statements, not asymptotic approximations. In the Gaussian case take the monic degree-$k$ polynomial orthogonal for $\mu$ and divide a degree-$(2k-1)$ polynomial by it. Orthogonality kills the quotient term; interpolation at its zeros integrates the remainder. The sign-change argument puts the zeros simply in $(0,t_0)$, and integrating squares of the Lagrange basis polynomials gives strictly positive weights. For Radau use the degree-$k$ polynomial orthogonal for $t\,d\mu$ and divide by its product with $t$. The same argument gives exactness through $2k$ and positivity of all $k+1$ weights, including the fixed endpoint. These standard tools underlie rational Stieltjes quadrature~\cite{alahmadi2022}.

The size-independent envelope requires more than the largest-node bound. Multiplication by $t$ on $L^2(\mu)$ is positive trace class, with eigenvalues precisely $t_0,t_1,\ldots$ and trace $1/8$. The Gaussian nodes are the eigenvalues of its compression to polynomials of degree below $k$. Hence $\sum_j\tau_j\le1/8$. For Radau use $L^2(t\,d\mu)$; changing the positive atomic weights does not change the multiplication operator's eigenvalues. Therefore
\begin{equation}
1\le P_0(z)=\prod_j(1+\tau_jz)\le\exp\!\left(z\sum_j\tau_j\right)\le e^{z/8}\quad(z\ge0).
\end{equation}
At each positive spectral node,
\begin{equation}
f(\pm\lambda_i)=P_0(\lambda_i^2)\big[1\pm\tanh(\lambda_i/2)\big]>0.
\end{equation}
Their ratio is $e^{\lambda_i}$. Since $f$ is real and $\bar C=-C$, $e^C\overline{f(C)e_1}=e^Cf(-C)e_1=f(C)e_1$. Tridiagonality puts $f(C)e_1$ in the first $n+1$ coordinates, and its spectral components are all nonzero. This proves Proposition~\ref{prop:polynomial}.

\subsection{Overlap normalization}
Write $\varpi_j=|v_j^\dagger e_1|^2$ for the boundary spectral weights. Pairing the positive and negative eigenvalues gives
\begin{equation}\label{eq:normalizationpoly}
\gamma_0:=\norm{f(C)e_1}^2
=\sum_{j=1}^N\varpi_jP_0(\lambda_j^2)^2\big[1+\tanh^2(\lambda_j/2)\big],
\qquad 1\le\gamma_0\le2e^{a^2/4}.
\end{equation}
The equality uses the sum over both signs; it is not a pointwise equality for $f(\lambda_j)^2$. Substitution in \eqref{eq:rateA} gives
\begin{equation}\label{eq:diagpoly}
A_{jj}=\frac{2P_0(\lambda_j^2)^2[1+\tanh^2(\lambda_j/2)]\varpi_j}{\gamma_0},
\qquad
 e^{-a^2/4}\varpi_j\le A_{jj}\le4e^{a^2/4}\varpi_j.
\end{equation}
These are diagonal damping bounds, not lower bounds on the smallest eigenvalue of $A$.

\subsection{Norm of the coherent completion}
The CAR inequality $\norm{c(u)}\le\sqrt2\norm u$ gives $\norm B^2\le2$ for the normalized jump. With $\mathscr D=-\beta\ad_H/2$, the derivation identity and $\mathscr D(B)=c(Cu)$ imply
\begin{equation}
\norm{\mathscr D Q}\le4a\Gamma.
\end{equation}
Real modular flow $e^{it\mathscr D}$ is unitary conjugation, hence an operator-norm isometry. Therefore $\norm{\sin(t\mathscr D)Q}\le t\norm{\mathscr DQ}$. The finite-dimensional functional calculus and the absolutely convergent integral
\begin{equation}
G=-i\int_0^\infty\frac{\sin(t\mathscr D)Q}{\sinh(\pi t)}\,dt,
\qquad \int_0^\infty\frac{t}{\sinh(\pi t)}\,dt=\frac14
\end{equation}
give $\norm G\le a\Gamma=a$. Scaling the noise by $\eta$ gives $\norm{\sqrt\eta B}^2\le2\eta$ and $\norm{\eta G}\le\eta a$. For the uniform chain, $\norm{\kappa H}\le|\kappa|(2n-1)/2$. These are strength bounds, not spatial-support or implementation-cost bounds.

\subsection{Physical drift, its similarity, and the spectrum}\label{app:rates}
For linear noise let $S=\sum_\alpha u_\alpha u_\alpha^\dagger$. The CAR computation for the completion gives the real covariance drift
\begin{equation}\label{eq:driftappendix}
K=\tanh(\ad_C/2)(S-\bar S),\qquad X_0=K-(S+\bar S).
\end{equation}
For $\J$-fixed jumps, $\bar S=M^{-1}SM^{-1}$. In a unitary eigenbasis of $C$, with $a_j=e^{\lambda_j}$ and $d_j=a_j+a_j^{-1}$, the scalar identity for $\tanh((\lambda_i-\lambda_j)/2)$ gives
\begin{equation}
\widehat X_{0,ij}=-\frac{2d_j}{a_i+a_j}\widehat S_{ij},\qquad
D_d^{1/2}\widehat X_0D_d^{-1/2}=-A,\qquad D_d=\diag(d_j).
\end{equation}
The Gram representation
\begin{equation}
A_{ij}=\sum_\alpha\int_0^\infty
2\sqrt{d_id_j}\,\widehat u_{i\alpha}\overline{\widehat u_{j\alpha}}
 e^{-(a_i+a_j)t}\,dt
\end{equation}
proves $A\succeq0$. One mode-complete jump makes it positive definite because the $a_j$ are distinct and their exponential functions are linearly independent. Also
$\tr A=\sum_j(1+a_j^{-2})\widehat S_{jj}=\tr(S+\bar S)=2\Gamma$.

The literal parity-dressed Heisenberg operators $ic_jP$ (equivalently $iPc_j$, with an overall sign) close with the transposed source drift. A change of one-particle eigenbasis transports this transpose by the corresponding conjugate unitary. Transposition preserves eigenvalues; it is not legitimate to replace this statement by closure of undressed $c_j$. The full spectrum, not only this invariant subspace or the covariance equation, follows from the fermionic quasi-free normal form of Barthel and Zhang~\cite[Propositions 5 and 6]{barthel2022}. In the present CAR normalization the eigenvalues are all negative subset sums of the eigenvalues of $A$, counting multiplicities. Thus a positive rate matrix gives a simple zero eigenvalue and relaxation to the stationary Gibbs state, with full gap $\gamma_1$ and even gap $\gamma_1+\gamma_2$. Jordan structure does not change these spectral sums.

Scaling by $\eta$ and adding $i\kappa[H,\cdot]$ changes the physical drift to
\begin{equation}
X=\eta X_0+2i\kappa C/\beta.
\end{equation}
The same diagonal similarity commutes with $C$ in its eigenbasis. The positive rapidities are consequently the eigenvalues of $\eta A-i(2\kappa/\beta)\diag(\lambda_j)$. Its similarity back to physical coordinates has condition number at most $\sqrt{\cosh a}$, since $2\le d_j\le2\cosh a$.

\subsection{A specialized displacement bound}\label{app:displacement}
Suppose there are $m_0$ linear jumps, place their modal coefficient columns in $\widehat U$, and set $s=\sqrt{a_{\min}a_{\max}}$. Let
\begin{equation}
R_0=\diag\left(\frac{a_i-s}{a_i+s}\right),\qquad
V_{i\alpha}=\frac{2\sqrt{s d_i}}{a_i+s}\widehat U_{i\alpha}.
\end{equation}
Direct subtraction yields
\begin{equation}\label{eq:displacement}
A-R_0AR_0=VV^\dagger,\qquad
\norm{R_0}=\tanh\!\left(\frac{\lambda_{\max}-\lambda_{\min}}4\right)=\theta.
\end{equation}
Iterating gives
\begin{equation}
A=\sum_{j=0}^{k-1}R_0^jVV^\dagger R_0^j+R_0^kAR_0^k.
\end{equation}
The first term has rank at most $km_0$. Compress to its kernel, of dimension at least $N-km_0$. The compression's trace is at most $\theta^{2k}\tr A=2\Gamma\theta^{2k}$. The min--max principle bounds the smallest eigenvalue by its average. If the dimension is at least two, the average of the two smallest eigenvalues is no larger than the average over the whole compression. This proves both forms of \eqref{eq:linearbound}. It is the finite Cauchy/displacement mechanism treated more broadly by Beckermann and Townsend~\cite{beckermann2017}, specialized here to the physical normalization and channel count.

At bounded bandwidth, take $k$ of order $N/m_0$ while keeping $N-km_0$ of order $N$. For fixed $m_0$ and polynomial $\Gamma$ the bound is exponentially small; an inverse-polynomial gap requires $m_0=\Omega(n/\log n)$. Taking $m_0=1$, $k=N-1$, and $\Gamma=1$ gives \eqref{eq:strictslow}.

%% file: sections/D_weighted_resolvent.tex
\section{Weighted resolvent estimate and the cubic gap}\label{app:resolvent}
Here $N\ge2$, $\ell=N+1$, and $\vartheta_j=j\pi/\ell$; set $\varpi_j=2\sin^2\vartheta_j/\ell$.

\begin{proposition}[Weighted positive-semidefinite damping]\label{prop:weighted} Suppose $A_0\succeq0$ has arbitrary rank and
$\mu \varpi_j\le(A_0)_{jj}\le h \varpi_j$, where $0<\mu\le h$, and put
$\mathsf M_0=A_0-i\diag(2\kappa\cos\vartheta_j)$, $\kappa\in\R\setminus\{0\}$, and $k=|\kappa|$. Define
\begin{equation}\label{eq:resconstants}
\begin{alignedat}{2}
K_0&=1+4h(1+\pi)/k, &\qquad \gamma_N&=\frac{2\mu}{K_0^2\ell^3},\\
t_0&=\frac{8h}{\sqrt3k}, &
\mathcal R_N&=\frac{(1+t_0)^2}{\gamma_N}
 +\frac{\ell^2}{6k}+\frac{16h\ell}{3k^2}.
\end{alignedat}
\end{equation}
Every eigenvalue has real part at least $2\gamma_N$, and
\begin{equation}\label{eq:strip}
\norm{(\mathsf M_0-zI)^{-1}}\le\mathcal R_N
\quad(0\le\Re z\le\gamma_N).
\end{equation}
If $\ell\ge18h/k$, one eigenvalue has real part at most $6\pi^2h/\ell^3$. Any complex perturbation $E$ with $\norm E\le(2\mathcal R_N)^{-1}$ leaves all eigenvalues of $\mathsf M_0+E$ strictly to the right of $\Re z=\gamma_N$. No diagonalizability or uniform eigenvector condition number is assumed.

\end{proposition}

We prove Proposition~\ref{prop:weighted} and then apply it to Theorem~\ref{thm:cubic}. Let $N\ge2$, $\ell=N+1$, $\vartheta_j=j\pi/\ell$, $s_j=\sin\vartheta_j$, $\varpi_j=2s_j^2/\ell$, and $\omega_j=2\kappa\cos\vartheta_j$. Assume $A_0\succeq0$ and $\mu \varpi_j\le(A_0)_{jj}\le h \varpi_j$. Rank deficiency and arbitrary positive-semidefinite off-diagonal correlations are allowed. Write $\mathsf M_0=A_0-i\diag(\omega_j)$ and $k=|\kappa|>0$.

\subsection{Weighted frequency separation}
Let $H_{N-1}=\sum_{r=1}^{N-1}r^{-1}$. The needed elementary bounds are
\begin{align}
\min_{l\ne j}|\omega_l-\omega_j|&\ge12k/\ell^2,\label{eq:spacingD}\\
\sum_{l\ne j}\frac{\varpi_l}{|\omega_l-\omega_j|}&\le\frac{2+2s_jH_{N-1}}k,\label{eq:sumD1}\\
\sum_{l\ne j}\frac{\varpi_l}{|\omega_l-\omega_j|^2}&\le\frac{2\ell}{3k^2}.\label{eq:sumD2}
\end{align}
For \eqref{eq:spacingD}, the smallest neighboring cosine difference is $2\sin(3\pi/(2\ell))\sin(\pi/(2\ell))$. Apply $\sin t\ge2t/\pi$ on $[0,\pi/2]$, including $\ell=3$. For \eqref{eq:sumD1}, use
\begin{equation}
\sin^2\vartheta_l\le s_j^2+2|\cos\vartheta_l-\cos\vartheta_j|,
\qquad
|\cos\vartheta_l-\cos\vartheta_j|\ge s_j|l-j|/\ell.
\end{equation}
The latter follows from the product formula for the cosine difference: the midpoint sine is at least $s_j/2$, and the half-difference sine is at least $|l-j|/\ell$. Summing the harmonic terms and the constant terms gives \eqref{eq:sumD1}. Finally,
\begin{equation}
\frac{\sin\vartheta_l}{\cos\vartheta_l-\cos\vartheta_j}
=-\frac12\left[\cot\frac{\vartheta_l-\vartheta_j}{2}
+\cot\frac{\vartheta_l+\vartheta_j}{2}\right]
\end{equation}
has absolute value at most $2\ell/(\pi|l-j|)$. For the second cotangent, distance to the nearest endpoint of $(0,\pi)$ is at least $\pi|l-j|/(2\ell)$. Squaring and summing $\sum_{l\ne j}|l-j|^{-2}\le\pi^2/3$ proves \eqref{eq:sumD2}.

\subsection{Schur reduction with positivity retained}
Factor $A_0=BB^\dagger$, writing its $j$th row as $b_j^\dagger$. For $z=x+iy$, choose $j$ whose $\omega_j$ is nearest to $-y$. For $l\ne j$, $|\omega_l+y|\ge|\omega_l-\omega_j|/2$. Put
\begin{equation}
q_l=-x-i(\omega_l+y),\quad
K(z)=I+\sum_{l\ne j}\frac{b_lb_l^\dagger}{q_l},\quad
s(z)=q_j+b_j^\dagger K(z)^{-1}b_j,
\end{equation}
and $T_N=8h\ell/(3k^2)$. Equations~\eqref{eq:sumD1}--\eqref{eq:sumD2} give, for $x\ge0$,
\begin{equation}
\norm{K(z)}\le K_j:=1+\frac{4h}{k}(1+s_jH_{N-1}),
\qquad \Re K(z)\succeq(1-xT_N)I.
\end{equation}
If $xT_N\le1/2$, then $\norm{K^{-1}}\le2$ and
\begin{equation}
\Re(b_j^\dagger K^{-1}b_j)
\ge\frac{\norm{b_j}^2}{2\norm K^2}
\ge\frac{\mu s_j^2}{\ell K_j^2}.
\end{equation}
For the first inequality set $v=K^{-1}b_j$ and use $\Re(v^\dagger Kv)\ge\norm v^2/2$ and $\norm v\ge\norm{b_j}/\norm K$.

The function $s/(1+4h/k+(4hH_{N-1}/k)s)$ is increasing. Since $s_j\ge\sin(\pi/\ell)\ge2/\ell$, $\sin(\pi/\ell)\le\pi/\ell$, and $H_{N-1}\le\ell$, we obtain
\begin{equation}
\frac{s_j}{K_j}\ge\frac{2}{\ell K_0},\qquad
\Re s(z)\ge-x+\frac{4\mu}{K_0^2\ell^3}=-x+2\gamma_N.
\end{equation}
For $x\le2\gamma_N$, the required accretivity condition holds: using $\mu\le h$,
\begin{equation}
2\gamma_NT_N\le\frac{2}{3(1+\pi)^2\ell^2}<\frac12.
\end{equation}
Elimination of the coordinates $l\ne j$ is valid because their diagonal factors and $K(z)$ are invertible; the remaining scalar Schur denominator is $s(z)$. It cannot vanish for $0\le x<2\gamma_N$. Positivity of $A_0$ already puts every eigenvalue of $\mathsf M_0$ in the closed right half-plane. Hence every eigenvalue has real part at least $2\gamma_N$.

\subsection{The whole strip resolvent}
Solve $(\mathsf M_0-zI)v=r$ with $0\le x\le\gamma_N$ and define
\begin{equation}
\nu_r=\sum_{l\ne j}\frac{b_lr_l}{q_l},\qquad
\norm{\nu_r}\le\sqrt{T_N}\norm r.
\end{equation}
The scalar equation is $s(z)v_j=r_j-b_j^\dagger K^{-1}\nu_r$, so
\begin{equation}
|v_j|\le\frac{1+2\sqrt{(A_0)_{jj}T_N}}{\gamma_N}\norm r
\le\frac{1+t_0}{\gamma_N}\norm r,
\qquad t_0=\frac{8h}{\sqrt3k}.
\end{equation}
Back substitution and \eqref{eq:spacingD} give
\begin{equation}
\norm{v_{-j}}\le\frac{\ell^2}{6k}\norm r
+2\sqrt{T_N(A_0)_{jj}}|v_j|+2T_N\norm r.
\end{equation}
Adding the two bounds yields exactly $\norm v\le\mathcal R_N\norm r$ with \eqref{eq:resconstants}, proving \eqref{eq:strip}. This estimates the inverse of the actual nonnormal matrix, rather than its distance from the spectrum alone.

If $\norm E\le1/(2\mathcal R_N)$, the Neumann identity on the line $\Re z=\gamma_N$ keeps $\mathsf M_0+tE-zI$ invertible for every $0\le t\le1$. Eigenvalues vary continuously as a multiset and initially lie strictly to the right of that line. None can cross it. This proves the stated perturbation conclusion without an eigenvector condition estimate.

\subsection{An endpoint eigenvalue gives the matching order}
Consider the disk centered at $-i\omega_1$ with radius $r=3(A_0)_{11}$. Since $\varpi_1\le2\pi^2/\ell^3$,
\begin{equation}
r\le6\pi^2h/\ell^3.
\end{equation}
If $\ell\ge18h/k$, this radius is at most half the frequency separation, and $rT_N\le16\pi^2h^2/(k^2\ell^2)<1/2$. Thus $\Re K(z)\succeq I/2$ throughout the disk; negative $x$ only improves this inequality. Its Schur correction satisfies $|b_1^\dagger K^{-1}b_1|\le2(A_0)_{11}<r$ on the boundary. Rouch\'e's theorem compares $s(z)$ with $q_1$ and gives one zero inside. The eliminated block is invertible there, so the zero is an eigenvalue of $\mathsf M_0$. Its nonnegative real part is at most $r$, proving the upper bound. The weighted reduction and endpoint argument have close antecedents in boundary-oscillator analysis~\cite[Sections 3.1--3.2]{becker2021}; here they retain arbitrary-rank positive damping with a diagonal envelope.

For the uniform Ising chain, $\lambda_j=\beta\cos\vartheta_j$ and $|v_j^\dagger e_1|^2=\varpi_j$. Equation~\eqref{eq:diagpoly} permits $\mu=\eta e^{-a_0^2/4}$ and $h=4\eta e^{a_0^2/4}$, where $a_0=|\beta|$. The full-spectrum identification in Appendix~\ref{app:rates} then gives the lower and upper bounds in Theorem~\ref{thm:cubic}. The constants are fixed only when $\beta,\eta,\kappa$ are fixed.

%% file: sections/E_perturbation.tex
\section{From coefficient errors to stationary-state error}\label{app:perturb}
The following constants make Theorem~\ref{thm:rounding} fully explicit. Write $a_0=|\beta|$, $N=2n$, and $\ell=N+1$. Use \eqref{eq:resconstants} with
\begin{equation}\label{eq:physicalconst}
\mu=\eta e^{-a_0^2/4},\quad h=4\eta e^{a_0^2/4},\quad k=|\kappa|,
\end{equation}
and define
\begin{equation}\label{eq:Jconstant}
\begin{aligned}
\chi&=\sqrt{\cosh a_0},\qquad b_0=2\eta(a_0+1)+2|\kappa|+1,\\
\mathcal J_N&=\frac{N}{2\pi}
\left(16b_0\chi^2\mathcal R_N^2+\frac4{b_0}\right).
\end{aligned}
\end{equation}
For fixed parameters, $\mathcal R_N=O(N^3)$ and $\mathcal J_N=O(N^7)$.

The sufficient coefficient radius is
\begin{equation}\label{eq:epsiloncertificate}
\eps_{\rm cert}(n,\beta,\eta,\kappa,\zeta):=\min\left\{
\begin{aligned}
&1,\quad \frac1{12\eta(a_0+1)\chi\mathcal R_N},\quad
\frac1{6\eta(a_0+1)},\\
&\frac{1-\tanh a_0}{24\eta(a_0+2)\mathcal J_N},\quad
\frac{\zeta}{6\eta(a_0+2)n\mathcal J_N}
\end{aligned}\right\}.
\end{equation}

\paragraph{Proof and error estimates.}
Let $u'=u+e$ as in \eqref{eq:physicalerror}. With $S=uu^\dagger$ and $S'=u'u'^\dagger$,
\begin{equation}
\norm{S'-S}\le(2+\eps)\eps\le3\eps.
\end{equation}
For any coefficient vector, not only a thermal one, the literal CAR calculation with the recomputed completion gives
\begin{equation}\label{eq:perturbeddrift}
\dot V=XV+VX^{\mathsf T}+Y,\quad
X=\eta\{\tanh(\ad_C/2)(S-\bar S)-S-\bar S\}+2i\kappa C/\beta,
\quad Y=-2i\eta(S-\bar S).
\end{equation}
These matrices are real in physical Majorana coordinates. The filter identity and the commutator bound give
\begin{equation}
\norm{\sin(t\ad_C)Z}\le2a_0t\norm Z,
\qquad
\norm{\tanh(\ad_C/2)Z}\le a_0\norm Z,
\end{equation}
since $\int_0^\infty t/\sinh(\pi t)\,dt=1/4$. Thus the actual drift and forcing perturbations satisfy
\begin{equation}\label{eq:XYerror}
\norm{X'-X}\le6\eta(a_0+1)\eps,\qquad
\norm{Y'-Y}\le12\eta\eps.
\end{equation} This estimate does not assume that rounding preserves $u'=M\bar u'$.

The unperturbed similarity from physical coordinates to the matrix in Appendix~\ref{app:resolvent} has condition at most $\chi=\sqrt{\cosh a_0}$. If $\eps_X:=\norm{X'-X}\le(2\chi\mathcal R_N)^{-1}$, its perturbed positive rapidities lie to the right of $\Re z=\gamma_N$, and the same Neumann estimate on the imaginary axis gives
\begin{equation}\label{eq:imagresolvent}
\norm{(i\omega I-X')^{-1}}\le2\chi\mathcal R_N\quad(\omega\in\R).
\end{equation}
The published quadratic spectrum theorem then gives a unique stationary Gaussian density and relaxation with the stated full spin gap~\cite{barthel2022}. This is not a strict-KMS conclusion.

If also $\eps_X\le1$, \eqref{eq:perturbeddrift} implies $\norm{X'}\le b_0=2\eta(a_0+1)+2|\kappa|+1$. Apply Fourier--Plancherel entrywise to the stable matrix semigroup and bound its operator norm by its Frobenius norm. On $|\omega|\le2b_0$, use \eqref{eq:imagresolvent}; on the two tails use the Neumann estimate $2/|\omega|$. Consequently
\begin{equation}
\int_0^\infty\norm{e^{tX'}}^2\,dt
\le\frac N{2\pi}\left(16b_0\chi^2\mathcal R_N^2+\frac4{b_0}\right)
=\mathcal J_N.
\end{equation}
No diagonalization or unproved semigroup prefactor is used.

Subtract the two stationary covariance equations. Their forcing difference is
$(X'-X)V+V(X'-X)^{\mathsf T}+Y'-Y$. Since $\norm V\le\tanh a_0\le1$, the stable Lyapunov integral gives
\begin{equation}
\norm{V'-V}\le\mathcal J_N(2\eps_X+\eps_Y)
\le12\eta(a_0+2)\mathcal J_N\eps.
\end{equation}
The Gaussian-state continuity inequality of Bittel et al.~\cite[Theorem 1]{bittel2025} is precisely the first inequality in \eqref{eq:Bittel}; a possible global sign convention for the covariance leaves its norm unchanged. Since $N=2n$, $\norm{V'-V}_1\le2n\norm{V'-V}$, proving the trace-distance estimate. The fourth tolerance in \eqref{eq:epsiloncertificate} ensures
\begin{equation}
\norm{V'}\le\tanh a_0+\frac{1-\tanh a_0}{2}<1,
\end{equation}
so the stationary Gaussian state is faithful. The other tolerances enforce the spectral, norm, and target trace-error bounds. At fixed parameters $\mathcal R_N=O(N^3)$ and $\mathcal J_N=O(N^7)$; the final trace-error tolerance is a sufficient order-$n^{-8}$ radius. This is not an optimal exponent, an implementation-cost theorem, or a robustness theorem for independent errors in $G$ or $H$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.96\textwidth]{figures/coefficient_certificate.pdf}
\caption{Coefficient-certificate diagnostics from the saved data at $\beta=\eta=\kappa=1$. (a) The analytic uniform strip-resolvent bound $\mathcal R_N$ compared with saved sampled resolvent maxima. Sampling does not certify a uniform supremum. (b) The sufficient supported coefficient tolerances for stationary trace distance at most $0.01$, evaluated from \eqref{eq:epsiloncertificate}. The small tolerances illustrate the conservatism of this certificate; they are not necessary error thresholds or optimal radii. The figure evaluates retained bounds and saved samples; it does not add a perturbation experiment.}\label{fig:certificate}
\end{figure}

%% file: sections/F_leakage.tex
\section{A positive forbidden Choi block}\label{app:leakage}
Let $\cL$ be a generator of the form \eqref{eq:GKSL}, not necessarily KMS symmetric, and let $\cS$ be a $*$-closed operator space containing identity \emph{and every original jump $B_\alpha$}. With $P_{\cS^\perp}$ the orthogonal projector for $\tau(A^\dagger B)$, the forbidden thermal leakage of a jump family can be measured by
\begin{equation}\label{eq:leakage}
\delta_{\cS}=\sum_\alpha
\norm{P_{\cS^\perp}\J(B_\alpha)}_{2,\tau}^{\,2}.
\end{equation}
A positive forbidden block in the normalized Choi matrix gives
\begin{equation}\label{eq:diamonddefect}
\inf_{K=K^\dagger}
\norm{(\cL^\sharp)_*-\cL_*-i[K,\cdot]}_\diamond
\ \ge\ \delta_{\cS}.
\end{equation}
Here $\cL^\sharp$ is the KMS adjoint and $*$ denotes the Schr\"odinger dual. If $\rho$ is stationary, the right side can be replaced by $2\delta_{\cS}$. It measures this optimized KMS-reversal defect, not distance to the nearest reversible generator, entropy production, or error in the stationary state.

\paragraph{Proof.}
Let the Hilbert-space dimension be $D_0$, let $\tau=D_0^{-1}\Tr$, and identify an operator $A$ with its normalized vectorization $|A\rangle\!\rangle=D_0^{-1/2}\operatorname{vec}A$. Thus its squared vector norm is $\tau(A^\dagger A)$. The normalized Choi matrix of the Schr\"odinger map $X\mapsto BXB^\dagger$ is $|B\rangle\!\rangle\langle\!\langle B|$.

Let $\Gamma_\rho(A)=\rho^{1/2}A\rho^{1/2}$. The KMS adjoint is $\cL^\sharp=\Gamma_\rho^{-1}\cL_*\Gamma_\rho$. Its Schr\"odinger dual has jump terms with operators $\J(B_\alpha)=\rho^{1/2}B_\alpha^\dagger\rho^{-1/2}$; all remaining terms are left or right multiplication. Such multiplication maps, including any Hamiltonian derivation, have Choi matrices whose terms have $|\Id\rangle\!\rangle$ on at least one side.

Project both Choi factors onto $\cS^\perp$, where $\cS$ is $*$-closed, contains $\Id$, and contains all original $B_\alpha$. For
$\Phi_K=(\cL^\sharp)_*-\cL_*-i[K,\cdot]$ this compression is exactly
\begin{equation}
P_{\cS^\perp}\operatorname{Choi}(\Phi_K)P_{\cS^\perp}
=\sum_\alpha|P_{\cS^\perp}\J(B_\alpha)\rangle\!\rangle
\langle\!\langle P_{\cS^\perp}\J(B_\alpha)|\succeq0.
\end{equation}
Its trace is $\delta_{\cS}$. The diamond norm is at least the trace norm of the normalized Choi matrix, by testing on a normalized maximally entangled state, and compression cannot increase trace norm. Thus $\norm{\Phi_K}_\diamond\ge\delta_{\cS}$ for every $K$.

If $\cL_*(\rho)=0$, then $\cL^\sharp(\Id)=0$. Both dual generators and the Hamiltonian derivation are trace-annihilating, so the Hermitian Choi matrix of their difference has trace zero. Its positive-part trace is at least the positive compression trace $\delta_{\cS}$, while its trace norm is twice that positive-part trace. This proves the factor-two improvement. Without stationarity the KMS adjoint need not be unital, so this extra step is not available. The statement concerns the linear-map defect written in \eqref{eq:diamonddefect}; it does not identify distance to an optimization over all reversible Lindblad generators.

%% file: c154_manuscript.bbl
\begin{thebibliography}{18}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Fagnola and Umanit{\`a}(2010)]{fagnola2010}
Franco Fagnola and Veronica Umanit{\`a}.
\newblock Generators of {KMS} symmetric {Markov} semigroups on {$B(h)$}:
  symmetry and quantum detailed balance.
\newblock \emph{Communications in Mathematical Physics}, 298\penalty0
  (2):\penalty0 523--547, 2010.
\newblock \doi{10.1007/s00220-010-1011-1}.
\newblock URL \url{https://arxiv.org/abs/0908.0967v1}.

\bibitem[Chen et~al.(2025)Chen, Kastoryano, and Gily{\'e}n]{chen2025}
Chi-Fang Chen, Michael~J. Kastoryano, and Andr{\'a}s Gily{\'e}n.
\newblock An efficient and exact noncommutative quantum {Gibbs} sampler.
\newblock arXiv:2311.09207v2, 2025.
\newblock URL \url{https://arxiv.org/abs/2311.09207v2}.

\bibitem[Ding et~al.(2025)Ding, Li, and Lin]{ding2025}
Zhiyan Ding, Bowen Li, and Lin Lin.
\newblock Efficient quantum {Gibbs} samplers with {Kubo--Martin--Schwinger}
  detailed balance condition.
\newblock \emph{Communications in Mathematical Physics}, 406:\penalty0 67,
  2025.
\newblock \doi{10.1007/s00220-025-05235-3}.
\newblock URL \url{https://arxiv.org/abs/2404.05998v5}.

\bibitem[Rouz{\'e} and Fran{\c c}a(2026)]{rouze2026}
Cambyse Rouz{\'e} and Daniel~Stilck Fran{\c c}a.
\newblock Rapid mixing of {Gibbs} samplers via quantum {Dobrushin--Shlosman}
  conditions.
\newblock arXiv:2610.03578v1, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.03578v1}.

\bibitem[Chen et~al.(2026)Chen, Ding, and Lu]{chen2026lsi}
Hongrui Chen, Zhiyan Ding, and Jianfeng Lu.
\newblock Size-independent logarithmic {Sobolev} inequalities for quantum
  {Gibbs} samplers.
\newblock arXiv:2610.31571v1, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.31571v1}.

\bibitem[Johnson et~al.(2016)Johnson, Ticozzi, and Viola]{johnson2016}
Peter~D. Johnson, Francesco Ticozzi, and Lorenza Viola.
\newblock General fixed points of quasi-local frustration-free quantum
  semigroups: from invariance to stabilization.
\newblock \emph{Quantum Information and Computation}, 16\penalty0
  (7--8):\penalty0 657--699, 2016.
\newblock \doi{10.26421/QIC16.7-8-5}.
\newblock URL \url{https://arxiv.org/abs/1506.07756v2}.

\bibitem[Carlen et~al.(2025)Carlen, Huse, and Lebowitz]{carlen2024}
Eric~A. Carlen, David~A. Huse, and Joel~L. Lebowitz.
\newblock Stationary states of boundary driven quantum systems: some exact
  results.
\newblock \emph{Physical Review A}, 111:\penalty0 012210, 2025.
\newblock \doi{10.1103/PhysRevA.111.012210}.
\newblock URL \url{https://arxiv.org/abs/2408.06887v2}.

\bibitem[Tupkary et~al.(2023)Tupkary, Dhar, Kulkarni, and
  Purkayastha]{tupkary2023}
Devashish Tupkary, Abhishek Dhar, Manas Kulkarni, and Archak Purkayastha.
\newblock Searching for {Lindbladians} obeying local conservation laws and
  showing thermalization.
\newblock \emph{Physical Review A}, 107:\penalty0 062216, 2023.
\newblock \doi{10.1103/PhysRevA.107.062216}.
\newblock URL \url{https://arxiv.org/abs/2301.02146v2}.

\bibitem[Li and Lu(2025)]{li2025}
Bowen Li and Jianfeng Lu.
\newblock Quantum space-time {Poincar{\'e}} inequality for {Lindblad} dynamics.
\newblock arXiv:2406.09115v3, 2025.
\newblock URL \url{https://arxiv.org/abs/2406.09115v3}.

\bibitem[Shibata and Katsura(2020)]{shibata2020}
Naoyuki Shibata and Hosho Katsura.
\newblock Quantum {Ising} chain with boundary dephasing.
\newblock \emph{Progress of Theoretical and Experimental Physics},
  2020\penalty0 (12):\penalty0 12A108, 2020.
\newblock \doi{10.1093/ptep/ptaa131}.
\newblock URL \url{https://arxiv.org/abs/2006.00746v2}.

\bibitem[Becker and Menegaki(2021)]{becker2021}
Simon Becker and Angeliki Menegaki.
\newblock The optimal spectral gap for regular and disordered harmonic networks
  of oscillators.
\newblock \emph{Journal of Functional Analysis}, page 109286, 2021.
\newblock \doi{10.1016/j.jfa.2021.109286}.
\newblock URL \url{https://arxiv.org/abs/2009.06572v1}.

\bibitem[Zhan et~al.(2026)Zhan, Ding, Huhn, Gray, Preskill, Chan, and
  Lin]{zhan2026}
Yongtao Zhan, Zhiyan Ding, Jakob Huhn, Johnnie Gray, John Preskill, Garnet
  Kin-Lic Chan, and Lin Lin.
\newblock Rapid quantum ground state preparation via dissipative dynamics.
\newblock \emph{Physical Review X}, 16:\penalty0 011004, 2026.
\newblock \doi{10.1103/wzb3-dbg9}.
\newblock URL \url{https://arxiv.org/abs/2503.15827v3}.

\bibitem[Schwarz(1970)]{schwarz1970}
Binyamin Schwarz.
\newblock Totally positive differential systems.
\newblock \emph{Pacific Journal of Mathematics}, 32\penalty0 (1):\penalty0
  203--229, 1970.
\newblock URL \url{https://msp.org/pjm/1970/32-1/pjm-v32-n1-p20-s.pdf}.

\bibitem[Alahmadi et~al.(2022)Alahmadi, Prani{\'c}, and Reichel]{alahmadi2022}
J.~Alahmadi, M.~S. Prani{\'c}, and L.~Reichel.
\newblock Rational {Gauss} quadrature rules for the approximation of matrix
  functionals involving {Stieltjes} functions.
\newblock \emph{Numerische Mathematik}, 151\penalty0 (2):\penalty0 443--473,
  2022.
\newblock \doi{10.1007/s00211-022-01293-0}.
\newblock URL
  \url{https://www.math.kent.edu/~reichel/publications/stieltjes.pdf}.

\bibitem[Barthel and Zhang(2022)]{barthel2022}
Thomas Barthel and Yikang Zhang.
\newblock Solving quasi-free and quadratic {Lindblad} master equations for open
  fermionic and bosonic systems.
\newblock \emph{Journal of Statistical Mechanics: Theory and Experiment}, page
  113101, 2022.
\newblock URL \url{https://arxiv.org/abs/2112.08344v5}.

\bibitem[Beckermann and Townsend(2017)]{beckermann2017}
Bernhard Beckermann and Alex Townsend.
\newblock On the singular values of matrices with displacement structure.
\newblock \emph{SIAM Journal on Matrix Analysis and Applications}, 38\penalty0
  (4):\penalty0 1227--1248, 2017.
\newblock \doi{10.1137/16M1096426}.
\newblock URL \url{https://arxiv.org/abs/1609.09494v1}.

\bibitem[Bittel et~al.(2025)Bittel, Mele, Eisert, and Leone]{bittel2025}
Lennart Bittel, Antonio~Anna Mele, Jens Eisert, and Lorenzo Leone.
\newblock Optimal trace-distance bounds for free-fermionic states: Testing and
  improved tomography.
\newblock \emph{PRX Quantum}, 6:\penalty0 030341, 2025.
\newblock \doi{10.1103/pzx6-nkfb}.
\newblock URL \url{https://arxiv.org/abs/2409.17953v3}.

\bibitem[Mori and Shirai(2020)]{mori2020}
Takashi Mori and Tatsuhiko Shirai.
\newblock Resolving discrepancy between {Liouvillian} gap and relaxation time
  in boundary-dissipated quantum many-body systems.
\newblock \emph{Physical Review Letters}, 125:\penalty0 230604, 2020.
\newblock \doi{10.1103/PhysRevLett.125.230604}.
\newblock URL \url{https://arxiv.org/abs/2006.10953v2}.

\end{thebibliography}
